\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\leansource}[3]{%
  T.-A. Vu-Le, \emph{#1}, Lean~4 formalization of #2 (2026).
  \newline\url{#3}.}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}

\newcommand{\calR}{\mathcal R}

\newcommand{\calA}{\mathcal A}
\newcommand{\TV}{d_{\rm TV}}

\hypersetup{
  pdftitle={A pointwise threshold and total variation for the Steger\textendash Wormald sampler},
  pdfauthor={Formal Network Science},
  pdfsubject={Uniformity questions of Steger and Wormald and of Kim and Vu},
  pdfkeywords={Random regular graph, sequential sampling, total variation, relative error, likelihood ratio}
}

\title[The Steger--Wormald sampler]{A pointwise threshold and total variation\\for the Steger--Wormald sampler}
\author{Formal Network Science}
\date{}

\begin{document}

\begin{abstract}
Steger and Wormald predicted that their sampler for simple
$d$-regular graphs on $n$ labeled vertices would lose uniformity
when $d$ grows faster than $\sqrt n$. This prediction fails in
total variation. For $d=o(n^{2/3})$, a run succeeds with probability
tending to one and the largest absolute error over all events tends
to zero. Kim and Vu asked whether the relative error for every graph
could stay small beyond $n^{1/3}$. It vanishes uniformly for
$d=o(\sqrt n)$.

Averaging over edge orders bounds the total probability missing
from any event. Rare orders that nearly force the last edges can
still make an individual graph far too likely.

We further determine where these notions of accuracy separate.
For $d\sim c\sqrt n$ with $0<c<c_*$, relative errors vanish
uniformly, where $c_*\approx0.9548$. For $c>c_*$, some graphs
are overrepresented by a factor exponential in $d$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The question}

Suppose each of $n$ teams must play $d$ different opponents.
We want every possible list of matchups to be equally likely.
The order of play does not matter. Each team has $d$ places to
fill. The Steger--Wormald sampler picks a pair of unfilled places
uniformly among those on distinct teams that have yet to meet.
It schedules the match and repeats. If it gets stuck before
every place is filled, it starts over.

The possible outcomes are the simple $d$-regular graphs on $n$
labeled vertices. Assume $1\le d<n$ and $nd$ even. If there are
$N$ such graphs, the uniform law $U$ gives each graph probability
$1/N$. Let $P$ be the law of the final output. There are two
ways to measure error. Total variation $\TV(P,U)$ is the largest
absolute error $|P(B)-U(B)|$ over all events $B$. For an individual
graph $G$, the ratio $NP(G)$ compares its probability with $1/N$.
Doubling a tiny probability makes a tiny absolute error but a
relative error of $100\%$.

Steger and Wormald~\cite[p.~396]{SW} predicted in 1999 that
approximate uniformity would fail when $d$ grows faster than
$\sqrt n$. They did not specify a measure of error in this
prediction. Kim and Vu~\cite[Section~9, p.~706]{KV} asked in 2006
whether
accurate probability ratios for \emph{every} graph could persist
beyond $n^{1/3}$.

\subsection{The answer}

The sampler can stay accurate on events even when it gives a
few schedules far too much weight. In total variation the prediction
of Steger and Wormald fails. For individual graphs the answer to
Kim and Vu is yes. Write $d=o(b_n)$ if $d/b_n\to0$ as $n\to\infty$.

\begin{mainanswer}
If $d=o(n^{2/3})$, a single run succeeds with probability tending
to one and $\TV(P,U)\to0$. If $d=o(\sqrt n)$, then
$\max_G\lvert NP(G)-1\rvert\to0$.
\end{mainanswer}

Round $n^{3/5}$ to a nearby even degree. It exceeds $\sqrt n$ by
a growing factor, yet every event has small absolute error.
Similarly, a degree near $n^{2/5}$ exceeds $n^{1/3}$ by a growing
factor while keeping every probability ratio close to one.

\subsection{Extensions}

Where do individual probabilities first become unreliable?
The answer depends on the constant multiplying $\sqrt n$.

\begin{extension}[Sharp pointwise threshold, Section~\ref{sec:threshold}]\label{ext:threshold}
Let $c_*=0.9548175\ldots$ be the constant in \eqref{eq:critical}.
For each fixed $\delta>0$,
\begin{itemize}
\item if $d\le(c_*-\delta)\sqrt n$, then
$\max_G\lvert NP(G)-1\rvert\to0$,
\item if $(c_*+\delta)\sqrt n\le d\le n/2$, then some graph has
$NP(G)\ge\exp(\Omega(d))$.
\end{itemize}
Here $\exp(\Omega(d))$ means at least $e^{bd}$ for some $b>0$.
The graph can be chosen to remain connected after deleting any
set of fewer than $d$ vertices.
\end{extension}

For $d$ close to $0.9\sqrt n$, every list of matchups is sampled
with small relative error. For $d$ close to $\sqrt n$, some lists
are too likely by a factor exponential in $d$. Total variation
still tends to zero in both examples. Even when the ratio is
large, the list itself can be extremely rare.

The fixed margin $\delta$ leaves open what happens when
$d/\sqrt n$ approaches $c_*$. How small a surplus in the degree
suffices to produce a large bias?

\begin{extension}[Near the threshold, Section~\ref{sec:window}]\label{ext:window}
If $d/\sqrt n\to c_*$ and
\[
 d-c_*\sqrt n-c_*^2\log d\longrightarrow+\infty,
\]
there are $d$-vertex-connected graphs for which $NP(G)\to\infty$.
\end{extension}

Even a surplus of order $\log d$ above $c_*\sqrt n$ can make a
schedule far too likely. For example, a surplus of $2\log d$
suffices. It remains open how close to the threshold all the
ratios stay near one.

How large can this bias be, and which schedules exhibit it?
The decisive feature is a group of teams with almost all their
matches inside the group.

\begin{extension}[Largest probability ratio, Section~\ref{sec:rates}]\label{ext:rates}
Put $M_P=\max_G NP(G)$. For fixed $c>0$,
\[
 \frac{\log M_P}{d}\longrightarrow J(c)
       \quad\text{if }d/\sqrt n\to c,\qquad
 \log M_P\sim 2d^3/n
       \quad\text{if }d/\sqrt n\to\infty,\ d=o(n).
\]
The function $J$ in \eqref{eq:J} is positive exactly for $c>c_*$.
Both formulas hold with $NP(G)$ in place of $M_P$ for every
target containing a clique of size $d$.
\end{extension}

A clique of size $d$ is a group of $d$ teams that all play one
another. Each has only one match left outside the group.
Such schedules attain the largest bias on the logarithmic scales
above. In the example $d\sim n^{3/5}$ the largest ratio is
$\exp((2+o(1))n^{4/5})$, even though the absolute error on
every event tends to zero.

\subsection{Prior work}

Steger and Wormald \cite[Theorems~2.1--2.3]{SW} distinguished
individual graph probabilities, probabilities of events and
one-run success. In the range $d\le n/2$ their prediction for
$d\gg\sqrt n$ holds for relative error by Theorem~\ref{thm:threshold}.
Wormald \cite[Section~5]{W} discussed possible failure of close probability
ratios past $n^{1/3}$. His Conjecture~5.1 concerns a positive lower
bound for success for \emph{every} $d\le n/2$. The bound
\eqref{eq:main} covers part of that range.

Kim and Vu \cite[Theorem~4 and Corollary~5]{KV04} obtained a
one-sided comparison yielding total variation convergence for
$d=o(n^{1/3}/\log^2 n)$. Their two-sided pointwise theorem
\cite[Theorem~2.2]{KV} holds up to $n^{1/3-\epsilon}$ for each
fixed $\epsilon>0$. They also asked in \cite[Section~9, p.~707]{KV} about bounded
probability ratios outside an exceptional set of vanishing measure.
The total variation bound gives ratios $1+o(1)$ outside such a set
for $d=o(n^{2/3})$.

Bayati, Kim and Saberi \cite[Theorem~2 and Section~4.1]{BKS} proved
total variation convergence for $d=O(n^{1/2-\epsilon})$ by
controlling one side of the likelihood. Their edge correction is
constant on eligible pairs in the regular case. The pointwise
result of Kryven, Versendaal and de Vries
\cite[Definition~2.2 and Theorem~2.3]{KVV} for general degree
sequences specializes here to
$d^2=O(\sqrt{nd}/\log^2(nd))$ without forbidden edges.

\subsection{Proof strategy}

Fix a target graph. It can be built in any order of its edges.
We average over these orders, taking account of how many pairs of
places are still available at each step. For total variation it
suffices to show that no graph gets much \emph{less} than its
uniform share. The sum of these shortfalls controls the error on
any event. Estimating the number of available pairs by its mean
leaves a deficit of $d^2/(12n)$ in the logarithm. Giving extra
weight to certain orders of edges that meet at a vertex recovers
this deficit to within $O(d^3/n^2)+o(1)$.

To control each individual ratio we also need upper bounds.
The danger comes near the end, when very few pairs are allowed.
If almost every pair is forbidden, most of the remaining places
belong to one team and its neighbors. Section~\ref{sec:proof}
bounds the contribution from such steps by counting the possible
remaining graphs. A coarse count suffices below the square-root
scale. Optimizing it in Section~\ref{sec:threshold} gives the
constant $c_*$.

For a matching lower bound, we arrange for the final edges to lie
inside a clique. The remaining places then force the completion.
Section~\ref{sec:threshold} measures the gain both during and
just before these final steps. Section~\ref{sec:window} keeps a
logarithmic correction. Section~\ref{sec:rates} matches the
upper and lower estimates for the largest ratio.

\section{Proof of the main theorem}\label{sec:proof}

Our first task is to bound the probability of each graph from
below in a single run. Summing these bounds controls both failure
and total variation. For the relative error we need a matching
upper bound, which requires an estimate for the rare edge orders
that leave very few legal pairs at the end.

\subsection{The sampler and the comparison law}\label{sec:sampler}
Write $\calR(n,d)$ for the family of simple $d$-regular graphs
on $[n]$ and $N=|\calR(n,d)|$. A vertex begins with $d$ points,
one per place. At each step choose a uniform unordered pair of
unused points whose vertices are distinct and not yet adjacent,
join those vertices, and mark the points used. Thus the chance
of choosing an eligible vertex pair is proportional to the product
of its remaining point counts. A run fails if unused points remain
but no pair is eligible. Runs are independent until success.

Let $A(G)$ be the probability that a single run produces $G$,
$s=\sum_G A(G)$ its success probability, and $P=A/s$. For $D=A$
or $P$, write $M_D=\max_G ND(G)$. For a nonempty event $B$,
$P(B)/U(B)$ averages $NP(G)$ over $G\in B$. Thus the largest
relative error over all nonempty events equals the largest
relative error on individual graphs. Write $a\ll b$ for $a/b\to0$.

\subsection{Success probability and total variation}
A common lower bound for $NA(G)$ controls the probability of
failure and the total probability missing from any event.

\begin{theorem}[Total variation]\label{thm:bulk}
For $d=O(n^{2/3})$, uniformly in $G\in\calR(n,d)$,
\begin{equation}\label{eq:main}
 NA(G)\ \ge\ \exp\{-O(d^3/n^2)-o(1)\}.
\end{equation}
Consequently $\liminf s>0$ in this range. If $d=o(n^{2/3})$ then
$s\to1$ and $\TV(P,U)\to0$.
\end{theorem}

\subsection{Likelihood of a target graph}\label{sec:likelihood}

The target family is nonempty. On a cycle of labels join each
vertex to its $\lfloor d/2\rfloor$ nearest neighbors on each
side, and to its antipode if $d$ is odd. Every target has positive
probability since its edges can be formed in any order.

The case $d=1$ is exact by symmetry. Take $d\ge2$ and set
\[
 m=nd/2,\quad \ell=d-1,\quad W=m\ell,\quad a=\ell/m,\quad x=d/n,\]
\[ L_k=1+\log(m/k),\quad L=L_1,\quad \lambda=1+\log(1/x).
\]
We use natural logarithms. Write $(u)_r=u(u-1)\cdots(u-r+1)$.
A \emph{site} is an edge of $G$. An order $\pi$ assigns the ranks
$1,\dots,m$ bijectively to the sites. Insert edges in decreasing
rank order. Just before the step with $t$ edges remaining, the
live set is $S_t=\{i:\pi(i)\le t\}$. Write $X_i(t)=\one_{i\in S_t}$,
$p=t/m$, $Y_i(t)=X_i(t)-p$ and $D_v(t)=\sum_{i\ni v}X_i(t)$.
We suppress $t$ where possible. Among the $B_t=\binom{2t}2$
point pairs the number inadmissible is
\begin{equation}\label{eq:delta}
 \Delta_t=\sum_v\binom{D_v}2+
             \sum_{g=uv\in E(G)}(1-X_g)D_u D_v,\qquad
 v_t=\Delta_t/B_t .
\end{equation}
Each live edge supplies at least one admissible pair, so
$B_t-\Delta_t\ge t$.

Denote expectation for a uniform order by $\E_0$, set
$f(v)=-\log(1-v)$ and put
\[
 \Xi=\sum_{t=1}^m f(v_t),\qquad
 P_*=\frac{N(d!)^n}{(2m-1)!!}.
\]
Here $P_*$ is the probability of simplicity for a uniform pairing
of the $nd$ points. The path comparison of \cite[(1.5)]{SW} gives
\begin{equation}\label{eq:ratio}
 NA(G)=P_*\E_0\ee^\Xi .
\end{equation}
Indeed the transition probability of a specified edge $uv$ is
$D_uD_v/(B_t-\Delta_t)$. Over the order the numerators multiply to
$(d!)^n$, and $\prod_t B_t=m!(2m-1)!!$.

\subsubsection{Pairs and triples}
Write $i\sim j$ when the two distinct sites meet.
There are $W$ unordered adjacent pairs. Order the ends of
each edge $g=uv$ arbitrarily and form the triples $(i,g,j)$
where $i\ne g$ meets $u$ and $j\ne g$ meets $v$.
All sites of a triple are distinct. There are $m\ell^2$ triples.
Equation \eqref{eq:delta} is the sum of $X_iX_j$ over adjacent
pairs plus the sum of $(1-X_g)X_iX_j$ over triples. Equivalently
it is the difference of a positive pair sum and a triple sum.
The positive sum uses adjacent pairs and the two outer sites of
each triple. A pair has multiplicity at most four in this sum.
For disjoint edges the possible middle edges join their endpoints,
and for incident edges there is at most one possible middle edge.

Let $H$ join two distinct sites if an endpoint of one is equal
or adjacent to an endpoint of the other. The positive pair sum
is supported on its edges.
Each site is in $2\ell$ adjacent pairs, is an outer site in
$2\ell^2$ triples and a middle site in $\ell^2$ triples. In
particular the maximum degree of $H$ is $O(d^2)$, and
\begin{equation}\label{eq:degree}
 v_t\le \min(1,C d^2/t),\qquad \sum_t v_t\le C d^2\lambda .
\end{equation}
Here and later $C$ denotes a positive constant which may change
between occurrences.

Each adjacent pair is live with probability $(t)_2/(m)_2$.
The probability that just the outer sites of a triple are live
is $(t)_2(m-t)/(m)_3$. Thus $z_t=\E_0 v_t$ is independent of $G$
and satisfies
\begin{equation}\label{eq:z}
 B_t z_t=\frac{\ell t(t-1)}{m-1}
       +\frac{\ell^2 t(t-1)(m-t)}{(m-1)(m-2)} .
\end{equation}
Put $P_t=\sum_{i\sim j}Y_iY_j$ with unordered pairs,
$Q_t=\sum Y_iY_j$ over triples and $C_t=\sum Y_iY_gY_j$ over
triples. For $\bar V=V-\E_0V$ we have
\begin{equation}\label{eq:central}
 \bar\Delta_t=(1-2\ell p)\bar P_t+(1-p)\bar Q_t-\bar C_t .
\end{equation}
Expand $(1-p-Y_g)(p+Y_i)(p+Y_j)$. The linear terms vanish
on summing, by equal incidences and $\sum_i Y_i=0$.
Every adjacent pair occurs $2\ell$ times as middle and outer
sites, giving the coefficient $-2\ell p$.

\subsubsection{The deterministic deficit}
For $2\le d\le n/2$ we need
\begin{equation}\label{eq:deficit}
 \log P_*+\sum_t f(z_t)=
 -\frac{d^2}{12n}+O(d^3/n^2+xL)+o(1).
\end{equation}
Set $\rho=d/(n-1)$ and $M=\binom n2$. The regular enumeration
formula of Liebenau and Wormald \cite[p.~2]{LW} gives
\[
 N/N_0\to1,\qquad
 N_0=\ee^{1/4}\binom{n-1}d^n\frac{\binom M m}{\binom{2M}{2m}} .
\]
This applies throughout the stated range, including bounded $d$
and $d\asymp\sqrt n$. Write $P_0=N_0(d!)^n/(2m-1)!!$.

The cancellation can be seen on a common grid. In $P_0$,
the factors from the ratio of the last two binomial coefficients
and the pairing count reduce to
$\prod_{j=0}^{m-1}(n(n-1)-2j-1)^{-1}$.
Let $S=\sum_{j=0}^{m-1} f(2j/(n(n-1)))$. Combining these even
grid points with the odd ones from $P_0$ gives
\[
 \log P_0+S=\tfrac14+m\log(1-1/n)
    +\sum_{i=0}^{d-1}\sum_{r=0}^{n-1}
       \bigl[f(u_i+h_r)-f(u_i)\bigr],
 \qquad u_i=\frac{i}{n-1},\quad h_r=\frac{r}{n(n-1)} .
\]
Since $u_i+h_r\le\rho\le3/4$, each difference is between
$h_r(1+u_i)$ and $h_r(1+u_i+1/(n-1)+4\rho^2)$.
This follows by bounding $f'$ at the endpoints.
The sum of the lower bounds is $d/2+(d-1)\rho/4$.
Use $-n\rho/2\le m\log(1-1/n)\le-d/2$ to get
\begin{equation}\label{eq:simplicity}
 \left|\log P_0+S-\tfrac14-\tfrac{d\rho}4\right|
       \le 2\rho+2d\rho^2 .
\end{equation}
In particular $\log P_*=-O(1+d^2)$ since $S\le4m\rho$.

For $y=1-t/m$ put $w=\rho y$ and $v=(\ell+\ell^2 y)/(2m)$.
Then $S=\sum_t f(w)$, $v\le\rho$ and $z_t\le\ell d/(2(m-1))\le\rho$
by \eqref{eq:z}. That formula gives
$1-1/t\le z_t/v\le m^2/((m-1)(m-2))\le1+8/m$.
In particular $|f(z_t)-f(v)|\le32\rho/t$.
The identity
\[
 v-w=\frac1n\left(1-w-2y-\frac{1-y}d\right)
\]
implies $|v-w|\le3/n$. Replacing $f(v)-f(w)$ by
$(v-w)/(1-w)$ costs at most $16(v-w)^2$. Moreover,
\[
 \left|\frac{v-w}{1-w}
    -\frac1n\left(1-2y-\frac{1-y}d-2\rho y^2\right)\right|
 \le \frac{8\rho^2+4\rho/d}n .
\]
The sum of the polynomial terms is
$-1/4-d\rho/3+\bigl(1-1/(2d)+\rho(1-1/(3m))\bigr)/n$.
Using $|d\rho-d^2/n|\le\rho$ and \eqref{eq:simplicity} yields
\begin{equation}\label{eq:grid}
 \left|\log P_0+\sum_t f(z_t)+\frac{d^2}{12n}\right|
   \le 200\rho\left(1+\sum_{t=1}^m\frac1t\right)+10d\rho^2 .
\end{equation}
This proves \eqref{eq:deficit}.

\subsection{Tilting by incident pairs}\label{sec:pairs}

Write $T_t=\sum_{s>t}1/s$, with sums ending at $m$,
and $T=T_0$. We first record the cancellation used when two
disjoint pairs of ranks are exchanged. For permutations
$\sigma,\tau$ of a finite set and a function $w$ write
$\delta w=w-w\circ\sigma-w\circ\tau+w\circ\sigma\circ\tau$.

\begin{lemma}\label{lem:difference}
On a finite set let $\sigma,\tau$ be permutations and suppose
$B\circ\sigma=B\circ\tau=-B$. For any weights $w$,
$\sum B\,\delta w=4\sum B w$.
\end{lemma}
\begin{proof}
Reindex the sums by the permutations and their composition.
\end{proof}

\subsubsection{The pair kernel}
The covariance for the live indicators of a uniform rank at
times $s,t$ is $K_{st}=\min(s,t)/m-st/m^2$.
Write $h_t=\sum_{s=1}^m K_{st}^2/s$.

\begin{lemma}\label{lem:kernel}
For $m\ge1$,
\[
 \sum_{t=1}^m\frac{h_t}{t}=\frac{1-m^{-2}}{12}.
\]
\end{lemma}
\begin{proof}
For $s\le t$ the summand $K_{st}^2/(st)$ equals
$(s/t)(1-t/m)^2/m^2$. Sum twice over $s<t$ and once over
$s=t$. The result is $\sum_{t=1}^m t(1-t/m)^2/m^2$,
which gives the formula by summing powers.
\end{proof}
The same split gives $h_t\le p^2(1+T_t)$ by bounding the
part $s\le t$ by $p^2$ and the rest by $p^2 T_t$. Thus
$\sum_t h_t/t^2\le2/m$, since $\sum_{t=1}^m T_t\le m$.

\subsubsection{A finite lower bound}
Let $D=2\ell$ denote the degree of the line graph. Put
$R_t=1+T_t^2$ and
\[
 \eta=m^{-1}+a+a^2D^2,\qquad
 \kappa=a^2D(1+D\eta),\qquad E=10^{13}(3m\kappa+T^2).
\]

\begin{proposition}\label{prop:pairs}
Suppose $d\ge2$ and $200\ell^2 T\le m$. Every simple regular
target satisfies
\[
 A(G)\ \ge\ \frac{(d!)^n}{(2m-1)!!}
   \exp\left\{\sum_t f(z_t)+\frac{\ell^3}{24m}(1-m^{-2})
                  -\frac{\ell^2}m(16+44E)\right\}.
\]
\end{proposition}

\begin{proof}
Here $\langle\,\cdot\,\rangle_b$ denotes expectation under weights
proportional to $\ee^{bF_2}$ for $0\le b\le1$, where
\[
 F_2=-a\sum_t\frac{P_t+W(t/m)^2}{t}
    =-a\sum_t\frac1t\sum_{i\sim j}X_i(t)X_j(t).
\]
The equality follows from regularity. We first establish, for
distinct sites $e,f,g$, with $\epsilon_t=10^{13}(\kappa R_t+T/t)$,
\begin{equation}\label{eq:pairlocal}
 \left|\langle Y_eY_f\rangle_b+ba\one_{e\sim f}h_t\right|
 \le p^2\epsilon_t,\qquad
 |\langle Y_eY_fY_g\rangle_b|\le p^3\epsilon_t .
\end{equation}
Throughout, $m\ge200$, $100aDT\le1$, and $p=t/m$.

\smallskip\noindent\emph{Rank costs.}
Let $c_i=\sum_{s\ge\pi(i)}1/s$ and $c_I=\sum_{i\in I}c_i$.
Summing in the opposite order gives
\[
 \sum_i c_i=m,\quad \sum_i c_i^2\le2m,\quad
 \sum_i X_i(t)c_i^2\le4tR_t.
\]
For the second estimate sum $\min(s,u)/(su)$ over $s,u$.
For the third split $c_i$ at $t$ and use the second estimate
with $m$ replaced by $t$.

Permuting ranks within $I$ changes $F_2$ by at most $2aDc_I$,
by counting the incident pairs of live sites in $I$ before
and after the permutation. For $|I|\le20$ the ratio of weights
is at most $2$ and differs from $1$ by at most $4aDc_I$.
For any real function $B$ of the ranks on $I$ with $|I|\le10$,
\begin{align}
 \langle |B|\rangle_b&\le2\E_0|B|,\nonumber\\
 |\langle B\rangle_b-\E_0 B|
 &\le100aD\langle |B|(1+c_I)\rangle_b .\label{eq:paircompare}
\end{align}
Indeed randomize the ranks of $I$ by reading them on a uniform
injection of $I$ into all sites. Extend this injection to a
permutation supported on the union of $I$ and its image, independently
of the order. Reindex the tilted sum by that permutation and
compare weights. Averaging over the injection costs at most
$c_I+|I|$ since $\sum_i c_i=m$.
In addition, for $j\notin I$ and a nonnegative function $w$ of one rank,
\begin{equation}\label{eq:pairoutside}
 \langle |B|w(\pi(j))\rangle_b\le
       4\langle |B|\rangle_b\,m^{-1}\sum_{r=1}^m w(r).
\end{equation}
Exchange $j$ with a uniform site outside $I$ and use the weight
ratio and $m/(m-|I|)\le2$.

\smallskip\noindent\emph{Covariance with a fixed set of ranks.}
Take distinct sites $e,h,f,j$, and write
\[
 U_s=(X_e(s)-X_h(s))(X_f(s)-X_j(s)),\qquad K=\sum_s U_s/s,
\]
\[
 \chi=\one_{e\sim f}-\one_{e\sim j}-\one_{h\sim f}+\one_{h\sim j}.
\]
For exchanges within $(e,h)$ and $(f,j)$ one has
$\delta F_2=-a\chi K$. For $B=ZU_t$ with $Z$ depending only
on other ranks, and any invariant bound $R$ for the change of
$F_2$ under either or both exchanges,
\begin{equation}\label{eq:pairtest}
 |4\langle B\rangle_b+ba\chi\langle BK\rangle_b|
     \le6\langle |B|R^2\rangle_b .
\end{equation}
Apply Lemma~\ref{lem:difference} to $\ee^{bF_2}$. Each of the
three Taylor remainders contributes at most
$\langle |B|R^2\rangle_b$ by
\[
 |\ee^y-\ee^z-(y-z)\ee^z|\le\tfrac12(y-z)^2(\ee^y+\ee^z)
\]
and invariance of $|B|$ and $R$ under both exchanges.

Suppose $Z\ge0$ depends on at most five sites outside $e,f$.
Then
\begin{equation}\label{eq:paircov}
 |\langle ZY_eY_f\rangle_b|\le2000\eta\langle Z\rangle_b .
\end{equation}
Indeed average $B$ over all $m^2$ choices of $h,j$. The average
is $ZY_eY_f$. The fraction with a collision or a hit on the
support of $Z$ is at most $15/m$, with $|B|\le Z$. For the
remaining choices set $I=\{e,h,f,j\}$. Use $|K|\le c_I$,
$R=2aDc_I$, $|\chi|\le2$ in \eqref{eq:pairtest}.
By \eqref{eq:pairoutside},
$\langle Z c_I\rangle_b\le16\langle Z\rangle_b$ and
$\langle Z c_I^2\rangle_b\le128\langle Z\rangle_b$.
This proves \eqref{eq:paircov}.

\smallskip\noindent\emph{The cost after centering.}
For any set $I$ of at most five sites put
\[
 M_s=\sum_{i\in I}X_i(s),\qquad
 Q_{is}=\sum_{j\sim i,\ j\notin I} Y_j(s),\qquad
 R=a\sum_s\frac{M_s}{s}\left(20+\sum_{i\in I}|Q_{is}|\right).
\]
This $R$ is invariant under permutations within $I$ and
bounds the change of $F_2$. At time $s$ the pairs internal to
$I$ contribute at most $5M_s$. For an external neighbor sum
subtract the common term $Ds/m$, which cancels as $M_s$ is
fixed. The remaining deterministic term at each site is
bounded by $5$. The random terms cost at most
$M_s\sum_{i\in I}|Q_{is}|$.
For $B$ depending only on ranks in $I$ we have
\begin{equation}\label{eq:pairsense}
 \langle |B|R^2\rangle_b\le
   3\cdot10^6\kappa\left\langle |B|\sum_{i\in I}c_i^2\right\rangle_b .
\end{equation}
Indeed Cauchy's inequality gives
\[
 R^2\le a^2 c_I\sum_s\frac{M_s}{s}
                  \left(800+10\sum_{i\in I}Q_{is}^2\right).
\]
In the weighted expectation with $Z=|B|c_I M_s$,
each $Q_{is}^2$ costs at most $D+2000D^2\eta$ by
\eqref{eq:paircov} at time $s$. Use $\sum_s M_s/s=c_I$ and
$c_I^2\le5\sum_{i\in I}c_i^2$.

\smallskip\noindent\emph{The signed term.}
Take $Z=1$ or $Z=Y_g$, writing $r=2$ or $3$ respectively.
For choices with all sites distinct let $I$ contain the
four exchanged sites and the site of $Z$ if present. Then
\[
 \left\langle |B|\left(1+\sum_{i\in I}c_i^2\right)\right\rangle_b
       \le 1000 p^r R_t .
\]
By \eqref{eq:paircompare} and conditioning independent ranks on
being distinct, the expectation is at most four times the
corresponding independent expectation. Expand
$(X_e+X_h)(X_f+X_j)$ times $1$ or $X_g+p$ into at most eight
terms. Each costs $p^r$ and an extra $c_i^2$ costs a factor of
at most $4R_t$ by the rank sums.

Use \eqref{eq:pairsense} in \eqref{eq:pairtest} and replace
$\langle BK\rangle_b$ by $\E_0 BK$ using
\eqref{eq:paircompare}. Since $|K|(1+c_I)\le
10(1+\sum_{i\in I}c_i^2)$ and $a^2D\le\kappa$, we get
\[
 \left|\langle B\rangle_b+\tfrac14 ba\chi\,\E_0 BK\right|
       \le 10^{11}\kappa p^r R_t .
\]
For independent ranks, $\E BK=4\one_{r=2}h_t$ by independence
between the exchanged pairs. The difference from $\E_0 BK$
is at most $1000p^{r-1}T/m$. In fact $|K|\le T$ and a given
collision has probability $1/m$, costing at most one live
requirement in each of the eight terms. Sum over at most ten
possible collisions and use that distinctness has probability
at least $1/2$.

Average again over $h,j$. The discarded choices cost at most
$2000p^r/t$ in total. For $r=2$ use $|B|\le X_e+X_h$ on the
discarded fraction of at most $5/m$. For $r=3$, unless
$h=j=g$, one swapped pair avoids $g$. Its absolute difference
times $X_g+p$ has expectation at most $8p^2$ by
\eqref{eq:paircompare}. The fraction discarded is at most $7/m$,
and the exceptional choice costs at most $3p/m^2$ using
$\langle X_g+p\rangle_b\le3p$.
For $r=2$ the average of $\chi$ with discarded choices set to
zero differs from $\one_{e\sim f}$ by at most $20D/m$, since
each other adjacency has frequency $D/m$. Use
$h_t\le p^2 T$ and $aD/m\le 1/t$. Thus this error is at
most $20p^2 T/t$, proving \eqref{eq:pairlocal}.

\smallskip\noindent\emph{Integration.}
Write $K_0=(1-m^{-2})/12$. We have $\sum_t\epsilon_t\le E$
by the rank sums. Subtracting \eqref{eq:pairlocal} at $b=0$
gives
\begin{align*}
 |\langle\bar P_t\rangle_b+baWh_t|&\le 2W p^2\epsilon_t,\\
 |\langle\bar Q_t\rangle_b|&\le aW h_t+2m\ell^2p^2\epsilon_t,\\
 |\langle\bar C_t\rangle_b|&\le 2m\ell^2p^3\epsilon_t .
\end{align*}
Indeed at most $W$ triples have adjacent outer sites. Thus
by Lemma~\ref{lem:kernel},
\[
 \left|\langle F_2\rangle_b-\E_0F_2-b\frac{\ell^3}m K_0\right|
      \le 2\frac{\ell^2}m E .
\]
Integrate in $b$ and subtract the upper bound at $b=1$. This yields
\[
 \log\E_0\ee^{F_2}-\langle F_2\rangle_1
      \ge-\frac{\ell^3}{2m}K_0-4\frac{\ell^2}m E .
\]
Since $d^2\le m$, \eqref{eq:z} gives $0\le z_t\le3/4$.
Insert the estimates for $\bar P_t,\bar Q_t,\bar C_t$ in
\eqref{eq:central} and use the tangent to $f$ at $z_t$.
From $t^2/4\le B_t(1-z_t)\le2t^2$ we obtain
\[
 \langle f(v_t)\rangle_1\ge f(z_t)
    +\frac{\ell^3}m\frac{h_t}{t}
    -8\ell^2\frac{h_t}{t^2}-40\frac{\ell^2}m\epsilon_t .
\]
Sum in $t$, using $\sum_t h_t/t^2\le2/m$ from
$h_t\le p^2(1+T_t)$. Finally apply Jensen's inequality,
\[
 \log\E_0\ee^\Xi\ge \log\E_0\ee^{F_2}+
                               \langle\Xi-F_2\rangle_1 ,
\]
and use \eqref{eq:ratio}.
\end{proof}

\subsubsection{A centered moment}
Put $D_2=-a\sum_t P_t/t$. It differs from $F_2$ by a constant.
For $0\le c\le2$ and $400\ell^2 T\le m$ we have
\begin{equation}\label{eq:raw}
 \left|\log\E_0\ee^{cD_2}
         -c^2\frac{\ell^3}{24m}(1-m^{-2})\right|
      \le32\frac{\ell^2}m E .
\end{equation}
Indeed apply the argument through \eqref{eq:pairlocal} with
$a$ replaced by $ca$, so $100caDT\le1$. Uniformly in $c$, the new
$\eta$ and $\kappa$ are bounded by $4\eta$ and $16\kappa$
using the original values on the right. The term from averaging
$\chi$ is covered by $20p^2T/t$ since $caD\le1$. Sum the pair estimate in \eqref{eq:pairlocal}
directly over adjacent pairs. Under the tilt by $bcD_2$,
the expectation of $cD_2$ differs from $bc^2\ell^3K_0/m$
by at most
$16caW\sum_t p^2\epsilon_t/t\le32\ell^2 E/m$.
Integration over $0\le b\le1$ gives \eqref{eq:raw}.

\subsubsection{Passage to the output law}
The cancellation uses
\begin{equation}\label{eq:constant}
 \frac{d^2}{12n}-\frac{a^2W}{24}
      =\frac{3d^2-3d+1}{12nd}.
\end{equation}
Under the hypothesis of Proposition~\ref{prop:pairs}, let $\sigma=d^3/n^2$ and
\[
 B(n,d)=10^{18}\bigl(x(1+T^2)+\sigma(1+\sigma)\bigr).
\]
Then
\begin{equation}\label{eq:bulk}
 N A(G)\ \ge\ (N/N_0)\exp\{-B(n,d)\}.
\end{equation}
Indeed let $u=\ell^2/m\le2x$. Since $T\ge1$, the hypothesis
implies $d^2\le m$ and $d\le n/2$. Use
$D\eta\le4u+8du^2\le4+32\sigma$ and
$u m\kappa=2\ell u^2(1+D\eta)\le8\sigma(5+32\sigma)$.
By \eqref{eq:constant} the difference between $d^2/(12n)$ and
$\ell^3(1-m^{-2})/(24m)$ is at most $x$. Together with
$\rho\le2x$ these bounds and \eqref{eq:grid} give \eqref{eq:bulk}.
For $d=1$ this inequality follows directly from
$\log P_0\ge-1/(4(n-1))$, by the same product formula and
$f(v)\ge v$.

For $d=O(n^{2/3})$ the hypothesis holds for all large $n$,
and $B(n,d)=O(d^3/n^2)+o(1)$ since $T\le1+\log m$.
Equation~\eqref{eq:bulk} gives \eqref{eq:main} by
$N/N_0\to1$, and we pass to the output law by summing lower bounds.

\begin{proposition}\label{prop:restart}
On a finite set let $u$ be a probability mass function and
suppose $p\ge c u$ pointwise with $c>0$ and $s=\sum p\le1$.
Then $s\ge c$ and for every event $B$,
$|p(B)/s-u(B)|\le1-c$.
\end{proposition}
\begin{proof}
Sum the lower bounds. The inequality $p(B)/s\ge c u(B)$
and its counterpart for $B^c$ bound both differences by $1-c$.
\end{proof}

Taking $p=A$ and $u=U$ in Proposition~\ref{prop:restart} gives
\[
 1-s,\ \TV(P,U)\le 1-\exp(-C d^3/n^2-\eta_n)
                 \le C d^3/n^2+\eta_n
\]
for $d=O(n^{2/3})$ and some $\eta_n\downarrow0$.
If $\gamma_n=\max_G|NA(G)-1|<1$, then $s\ge1-\gamma_n$ and
$\max_G|NP(G)-1|\le2\gamma_n/(1-\gamma_n)$.

For the exceptional-set question of \cite[Section~9]{KV}, put
$h=\sqrt{\TV(P,U)}+1/(n+1)$ and $B=\{G:|NP(G)-1|>h\}$.
Summing separately over the positive and negative differences gives
\[
 hU(B)\le\sum_{G\in B}|P(G)-U(G)|\le 2\TV(P,U).
\]
Consequently $U(B)\le2h$ and $P(B)\le2h+\TV(P,U)$.
Thus for $d=o(n^{2/3})$ the ratios converge uniformly to one
outside a set of vanishing probability under both laws.

This proves Theorem~\ref{thm:bulk} and the assertion about
total variation in the main theorem. To prove the assertion on
individual graphs we next bound $NA(G)$ from above. The estimates
are stated for all $d=o(n)$ where possible so that they also
apply to the largest ratios in Theorem~\ref{ext:rates}.

\subsection{Prescribed ranks under a smooth tilt}\label{sec:tilt}

Assume $d=o(n)$ until stated otherwise. Let $\phi$ agree with $f$
up to $3/4$ and with its tangent there above $3/4$.
It is increasing, $0\le\phi\le f$ on $[0,1)$, and $\phi'$ is bounded
by four and Lipschitz with constant sixteen. Put
\begin{equation}\label{eq:tilt}
 r_0=\lfloor m x^6\rfloor,\qquad F=\sum_{t>r_0}\phi(v_t),\qquad
 \frac{\dd\PP_b}{\dd\PP_0}=
            \frac{\ee^{bF}}{\E_0\ee^{bF}},\quad 0\le b\le1 .
\end{equation}
The cutoff $r_0$ is zero for $d=O(n^{2/3})$ and ensures
$L_{r_0+1}=O(\lambda)$ even when $x$ tends slowly to zero.
Estimates are uniform in $G$ and $b$.

\subsubsection{The cost of moving a prescribed set}
Use $H(i)$ for the sites with an endpoint in either closed
neighborhood of the endpoints of $i$. This includes $i$ and
has size at most $D=2d(d+1)$. For two live sets $S,T$ of equal
size $t$, write $\Delta(S)$ for \eqref{eq:delta} and
$D_v(S)$ for the degree at $v$ in $S$. Then
\begin{equation}\label{eq:charge}
 \Delta(S)-\Delta(T)\le
    4\sum_{i\in S\setminus T}|H(i)\cap S|
   +\sum_{h=uv\in T\setminus S}D_u(S)D_v(S).
\end{equation}
Indeed index the $2t$ points by the endpoints of the live
sites. Pairs touching a new site of $S$ cost at most four per
interacting pair of sites. Among retained sites an increase
requires a newly blocking edge $h$.

For an order $\pi$ and a site $h=uv$ define the blocking cost
\[
 c_\pi(h)=\sum_{r_0<t<\pi(h)} D_u(t)D_v(t)/t^2 .
\]
By \eqref{eq:delta} and $\Delta_t\le2Dt$,
$\sum_h c_\pi(h)\le2D\sum_{t>r_0}1/t\le C m x\lambda$.
Call $h$ cheap if $c_\pi(h)\le\sqrt{x\lambda}$.
All but $O(m\sqrt{x\lambda})=o(m)$ sites are cheap, for
\emph{every} order.

Fix distinct ranks for the sites of a set $I$ of size $q\le m/8$.
From each order $\pi$ realizing these ranks, exchange them with
distinct destinations in the upper half of the rank list outside
the assigned ranks, occupied by cheap sites. There are at least
$(m/8)^q$ choices. The image order $\rho$ determines both the
destinations, by their labels in $I$, and $\pi$.
Let $i_j$ denote the site of rank $j$ in $\rho$ and put
\[
 c(i)=|\{e\in I:i\in H(e)\}|,\qquad
 w_j=\sum_{\substack{t>\max(q,r_0)\\t\ge j}} t^{-2}.
\]
We have $0\le c(i)\le q$, $\sum_i c(i)\le qD$, $w_j\le 1/q$
and $\sum_j w_j\le L_{r_0+1}$. The interaction charge is
\begin{equation}\label{eq:exchange}
 b(F(\pi)-F(\rho))\le Cq+C\sum_j w_j c(i_j).
\end{equation}
For $t\le q$ use boundedness of $\phi$. For $t>m/2$ at most
$O(qd^2)$ pair and triple terms change at a step, at a total cost
$O(qd^2/m)$. In the remaining range use \eqref{eq:charge} with
$S=S_t(\pi)$, $T=S_t(\rho)$. The new sites lie in $I$, so the
first sum is at most $4(q^2+\sum_{j\le t}c(i_j))$.
Divide by $B_t\ge t^2$ and sum. The second sum, after
division by $B_t$, costs at most $\sum_h c_\pi(h)$ over the
displaced cheap sites. The Lipschitz bound gives \eqref{eq:exchange}.

\subsubsection{A uniform bound for assignments}
There is an absolute $K$ such that, for all sufficiently large $n$,
every assignment $\calA$ of $q$ distinct ranks has
\begin{equation}\label{eq:forced}
 \PP_b(\calA)\le (K/m)^q,\qquad 1\le q\le m .
\end{equation}
To prove this let $M=M(b)$ be the maximum of
$m\PP_b(\calA)^{1/q}$ over all such assignments. This finite
maximum is continuous and $M(0)\le\ee$, since $(m)_q\ge(m/\ee)^q$
by averaging the largest $q$ terms in
$\log(m!)\ge m(\log m-1)$. For any nonnegative functions $y_j$
of the site of rank $j$, summing over the distinct labels on any
subset of ranks and then allowing repetitions gives
\[
 \E_b\prod_{j\in U} y_j(i_j)
    \le\prod_{j\in U}\left(\frac M m\sum_i y_j(i)\right).
\]
Expand in subsets to obtain
\begin{equation}\label{eq:product}
 \E_b\prod_j (1+y_j(i_j))\le
          \exp\left(\frac M m\sum_{j,i}y_j(i)\right).
\end{equation}

Set $y_j(i)=\exp(Cw_j c(i))-1$. Since $w_jc(i)\le1$,
this is at most $C'w_j c(i)$. Hence the exponential moment of
the last term of \eqref{eq:exchange} is at most
$\exp(C M q x\lambda)$ by \eqref{eq:product} and
$L_{r_0+1}=O(\lambda)$. Summing \eqref{eq:exchange} in
exponential form over the distinct images gives
$m^q\PP_b(\calA)\le8^q\exp(Cq+C M q x\lambda)$.
For $q>m/8$ use $0\le F\le C m$ and the same falling
factorial bound. Thus
\[
 M\le\exp(C_1+C_2 M x\lambda).
\]
At $M=K:=\exp(C_1+1)>\ee$ this fails for large $n$, since
$x\lambda\to0$. Continuity prevents $M$ from reaching $K$,
proving \eqref{eq:forced}.

We will use the consequence
\begin{equation}\label{eq:star}
 \PP_b(v_t>\alpha)\le C^t x^{\alpha(t-1)}
       \qquad(0<\alpha<1,\ t\ge2).
\end{equation}
For the simple graph on $S_t$ joining distinct interacting sites,
$4|E(H[S_t])|\ge\Delta_t>\alpha B_t$ forces a site
of degree at least $j=\lceil\alpha(t-1)\rceil$ in $H[S_t]$.
Choose its rank and $j$ neighbor ranks in at most $t2^{t-1}$
ways. Their labels have at most $m(Cd^2)^j$ choices.
Apply \eqref{eq:forced}.

\subsection{A truncated quadratic exponential moment}\label{sec:matrix}

A single live set is uniform among sets of size $t$. We can
generate it by choosing sites independently and conditioning on
the size. Before conditioning, a truncation controls the linear
forms obtained by exposing a subset of the sites.

\begin{lemma}\label{lem:quad}
Let $X_1,\ldots,X_m$ be independent Bernoulli variables of mean
$p\in[0,1]$ and put $Y_i=X_i-p$. Suppose
$|B_{ij}|\le M_{ij}\le A$, and that the row and column sums of
$M$ are at most $D$, with $A,D\ge0$. For $I\subseteq[m]$, put
$Y^I_j=Y_j\one_{j\in I}$ and
\[
 \mathcal W_I=\{\max_i\sum_j M_{ij}|Y^I_j|\le K\}.
\]
If $K\ge0$ and
\begin{equation}\label{eq:regime}
 |b|K,\quad |b|pD,\quad b^2pAD\ \le\ 10^{-3},
\end{equation}
then
\[
 \E\left[\one_{\mathcal W_I}
    \exp\left(b\sum_{i\ne j\in I}B_{ij}Y_iY_j\right)\right]
 \le\exp(256 b^2p^2ADm).
\]
\end{lemma}

\begin{proof}
The linear estimate $\E\exp(uY_i)\le\exp(2pu^2)$ for $|u|\le1$
follows from $\ee^v\le1+v+2v^2$ on $[-1,1]$ and $\E Y_i^2\le p$.
Put
\[
 \alpha=64 b^2p,\quad V_I=\|B Y^I\|_2^2,\quad
 H_*=\max_{I\subseteq[m]}\E[\one_{\mathcal W_I}\ee^{\alpha V_I}].
\]
For fixed $Y$, color the indices of $I$ independently red
or blue with equal probabilities. Retain the terms with $i$
red and $j$ blue and multiply by four. Their color average
is the full off-diagonal sum. Apply Jensen's inequality in the
colors. For each coloring with blue set $J$, enlarge
$\mathcal W_I$ to $\mathcal W_J$ \emph{before} integrating
the red variables. On this event $|(BY^J)_i|\le K$ for every $i$.
The linear estimate with $u_i=4b(BY^J)_i$ bounds the resulting
conditional moment by $\exp(32 b^2pV_J)$. Thus the left hand
side of the lemma is bounded by $H_*$.

Write $C=B^{\mathsf T}B$. Then $V_I$ is the sum of a diagonal
part $\sum_{j\in I}C_{jj}Y_j^2$ and an off-diagonal quadratic
form with matrix $C$. Use
$2\ee^{u+v}\le\ee^{2u}+\ee^{2v}$ to bound their joint moment.
For the diagonal part $2\alpha C_{jj}\le2\alpha AD\le1$, so
$\ee^v\le1+2v$ for $0\le v\le1$ and independence bound this
term by $\exp(4\alpha pADm)$ without any restriction.

For the off-diagonal part at parameter $2\alpha$, repeat
the coloring argument. On $\mathcal W_J$,
$|(CY^J)_i|\le DK$ by the column bound and
$8\alpha DK\le512(|b|K)(|b|pD)\le1$.
The conditional exponent is at most
\[
 128p\alpha^2\|CY^J\|_2^2
 \le128p\alpha^2D^2V_J\le\alpha V_J .
\]
Indeed Cauchy--Schwarz with the row and column bounds gives
$\|B^{\mathsf T}\|_{2\to2}\le D$, and
$128p\alpha D^2=8192(|b|pD)^2\le1$.
Consequently $2H_*\le\exp(4\alpha pADm)+H_*$, as required.
\end{proof}

\subsubsection{The outer pair of a triple}
For the triples of Section~\ref{sec:likelihood} put
\[
 O_t=(1-p)Q_t-C_t=\sum_{(i,g,j)}(1-X_g)Y_iY_j .
\]
For independent Bernoulli variables set
$M_{ij}=4\one_{j\in H(i)}$, so $A=4$ and
$D=8d(d+1)$. The conclusion of Lemma~\ref{lem:quad} holds
for $O_t$ with $I=[m]$ if we replace $b$ by $8b$ in
\eqref{eq:regime} and on the right hand side.
Indeed color sites independently as before. Retain the triples
with $g$ red and $i,j$ blue. Since the three sites are distinct,
the color average times eight gives $O_t$. Apply Jensen's
inequality. Fix the red variables and retain only the restriction
$\mathcal W_J$ for the blue set $J$. For every value of the red
variables, the remaining coefficients are dominated by $M$
since at most four middle sites complete a given ordered outer
pair. Use Lemma~\ref{lem:quad} on $J$.
For $P_t$ take $B_{ij}=\tfrac12 M_{ij}$ with
$M_{ij}=\one_{i\sim j}$, $A=1$ and $D=2\ell$.

\subsubsection{Restriction and conditioning}
For $p=t/m$ and independent variables the event
$\sum_i X_i=t$ has probability at least $1/(m+1)$, by comparing
successive binomial probabilities. Conditional on this event,
the occupied sites have the law of $S_t$ under $\PP_0$.
Thus each of the preceding estimates holds under $\PP_0$ with
an extra factor $m+1$, for the full set of sites and the
restriction at that time. We will apply convexity over times
before charging this factor.

\subsection{The smooth part of the likelihood}\label{sec:normal}

Put $\mathcal N(G)=P_*\E_0\ee^F$. Uniformly over the target we have
\begin{align}
 \log\mathcal N(G)&=o(1) &&(d=O(\sqrt n)),\label{eq:normal}\\
 \log\mathcal N(G)&=o(d^3/n) &&(\sqrt n\ll d=o(n)).\label{eq:large}
\end{align}
The small-degree lower bound follows by the proof of
Proposition~\ref{prop:pairs}. In fact $r_0=0$ and the same
tangent bound at $z_t$ holds with $f(v_t)$ replaced by
$\phi(v_t)$. For the other lower bound use Jensen's inequality
and convexity of $\phi$,
\[
 \log\mathcal N(G)\ge \log P_*+\sum_{t>r_0} f(z_t).
\]
The omitted terms cost $O(xr_0)=o(d^3/n)$, so \eqref{eq:deficit}
suffices.

\subsubsection{Typical local degrees}
Set $r=\max(r_0,\lceil L^{10}\rceil)$ and
$J=\sum_{t>r}1/t=O(\lambda)$.
Consider the event $\mathcal W$ that at every time $t$, every
site has at most $C(dp+L)$ live neighbors in the line graph
and at most $C(d^2p+L)$ live sites in its contact set $H(i)$.
For $d=O(\sqrt n)$ we also require no contacts between
distinct sites in $S_r$. Then
\begin{equation}\label{eq:typical}
 \PP_1(\mathcal W)=1-o(1).
\end{equation}
Indeed for a set $A$ of $D$ sites the probability that a given
subset $B$ lies in $S_t$ is at most $(Kp)^{|B|}$ by
\eqref{eq:forced}, summing over assigned ranks. Hence
\[
 \E_1 2^{|A\cap S_t|}
   =\sum_{B\subseteq A}\PP_1(B\subseteq S_t)
   \le(1+Kp)^D\le \exp(KDp).
\]
Take $C$ large enough and sum the resulting tail bounds over
sites and times. For the extra condition use the same
prescribed-rank bound for a pair. The failure probability is
$O(md^2(r/m)^2)=O(xr^2)=o(1)$.

\subsubsection{A one-sided comparison}
The uncentered version of \eqref{eq:central} is
\begin{equation}\label{eq:independent}
 B_t v_t=W p^2+m(1-p)\ell^2p^2+(1-2at)P_t+O_t .
\end{equation}
The first two terms divided by $B_t$ differ from $z_t$ by
at most $9\rho/t$. Indeed their ratio to $B_t$ is
$v+v/(2t-1)$ with $v$ as in Section~\ref{sec:likelihood}.
Write $s_t=\phi'(v_t)$. Then $1\le s_t\le4$ and $s_t-1\le4v_t$.
For $0\le q\le1$ use the identity
\[
 \frac{s_t(1-2at)}{B_t}+\frac{qa}t
       =\frac{s_t(1-a)}{B_t}-(s_t-q)\frac at .
\]
On $\mathcal W$ one has $t v_t\le C(d^2p+L)$ by counting
contacts. Applying $\phi(v_t)-f(z_t)\le s_t(v_t-z_t)$ gives
\begin{equation}\label{eq:res}
 \phi(v_t)\le f(z_t)+36\rho/t-qaP_t/t+
       (\gamma_t|P_t|+4|O_t|)/t^2,
\end{equation}
where one may take
$\gamma_t=4+a\bigl(C(d^2p+L)+(1-q)t\bigr)$.

In the range $d=O(\sqrt n)$ take $q=1$, so $\gamma_t=O(1)$.
The first $r$ ranks have $v_t=0$ and $P_t=-Wp^2\le0$
on $\mathcal W$, by the extra condition there.
For $\sqrt n\ll d=o(n)$ take $q=0$, so
$\gamma_t=O(1+dp)$, and pay at most
$4(r-r_0)\le4\lceil L^{10}\rceil$ for the first retained ranks.
Consequently on $\mathcal W$,
\begin{equation}\label{eq:dom}
 F\le S_*+q D_2+\sum_{t>r}(\gamma_t|P_t|+4|O_t|)/t^2,
\end{equation}
where
\[
 S_*=\sum_{t=1}^m f(z_t)+36\rho T +4(1-q)\lceil L^{10}\rceil .
\]
Here $T=\sum_{t=1}^m1/t$ as in Section~\ref{sec:pairs}.

\subsubsection{Averaging in time}
Let $\beta=L^{-2}$ in the small-degree case and
$\beta=1$ in the large-degree case. Write $u=1-\beta$ and
$c=1/u$ in the first case, $c=0$ in the second, so $uc=q$.
Use weights $w_t=\beta/(tJ)$ for $t>r$. Set
\[
 b_t=\frac{J\gamma_t}{\beta t},\qquad
 b'_t=\frac{4J}{\beta t},\qquad
 R_t'=b_t|P_t|+b'_t|O_t|.
\]
The final sum in \eqref{eq:dom} equals $\sum_{t>r}w_t R_t'$.

For a fixed $t>r$, the restrictions $\mathcal W_{[m]}$
of Lemma~\ref{lem:quad} hold on $\mathcal W$ with
$K=C(dp+L)$ for $P_t$ and $K=C(d^2p+L)$ for $O_t$, since
$|Y_i|\le X_i+p$. Apply that lemma and the outer-pair estimate,
using both signs. By bounding the exponential of the sum by the
sum of the exponentials at twice the parameters, we obtain
\begin{equation}\label{eq:moment}
 \E_0[\one_{\mathcal W}\exp R_t']\le4(m+1)\ee^{E_*},
 \qquad E_*=
 \begin{cases}
   C L^6 x & (d=O(\sqrt n)),\\
   C \lambda^2 d^2/n & (\sqrt n\ll d=o(n)).
 \end{cases}
\end{equation}
Here we enlarge $\mathcal W$ to the relevant restriction at
time $t$ and condition on the size as in Section~\ref{sec:matrix}.

To check \eqref{eq:regime}, in the first case both parameters
are $O(L^3/t)$, even after including all fixed multipliers.
Thus $|b|K+|b|pD=O(L^3x+L^4/t)$ and
$b^2 p A D=O(L^6 x/t)$, both $o(1)$.
The exponential cost is $O(L^6 d^2/m)$.
In the second case the outer pair uses $O(\lambda/t)$, giving
the same bounds with $\lambda$ in place of $L^3$ and a cost
$O(\lambda^2 x)$. For incident pairs the parameter is
$O(\lambda(1+dp)/t)$. Here
\[
 |b|K+|b|pD=O\bigl(\lambda(x+L/n+L/t)\bigr),\qquad
 b^2pAD=O\bigl(\lambda^2(1/t+d^2/m)/n\bigr).
\]
These tend to zero since $t>L^{10}$ and $x\lambda\to0$.
The cost is $O(\lambda^2(1+d)^2d/m)$, proving \eqref{eq:moment}.

Set $A_*=\log\E_0\exp(cD_2)$ and
$B_*=\log(4(m+1))+E_*$. By convexity of the exponential,
\[
 \E_0\left[\one_{\mathcal W}
      \exp\bigl(F-S_*-u A_*-\beta B_*\bigr)\right]\le1 .
\]
Indeed use \eqref{eq:dom} and weights $u,w_t$ on $cD_2-A_*$
and $R_t'-B_*$, whose exponentials integrate to at most one
on $\mathcal W$. Taking logarithms and using \eqref{eq:typical}
gives
\[
 \log\E_0\ee^F\le S_*+u A_*+\beta B_*+o(1).
\]
At $d=O(\sqrt n)$, \eqref{eq:raw} gives
$u A_*=d^2/(12n)+o(1)$ since $c\to1$ and
$\ell^2 E/m=o(1)$. Also $\beta B_*=o(1)$.
For $\sqrt n\ll d=o(n)$, $u=0$ and $B_*=o(d^3/n)$.
Use \eqref{eq:deficit} to conclude \eqref{eq:normal} and
\eqref{eq:large}.

Since $NA(G)\ge\mathcal N(G)$, \eqref{eq:large} implies
$-\log s=o(d^3/n)$ in the large-degree case.
The difference $\log M_P-\log M_A=-\log s$ is therefore
negligible on the stated scale in both ranges.

\subsection{The last almost blocked step}\label{sec:last}

Continue to assume $d=o(n)$. It remains to bound
\begin{equation}\label{eq:residual}
 \frac{NA(G)}{\mathcal N(G)}=\E_1\ee^{\Xi-F}.
\end{equation}
Set
\[
 U=3\log\lambda,\qquad \epsilon=\ee^{-U},\qquad
 Q_*=\max\{t:f(v_t)>U\},\qquad \alpha=\lambda^{-1/2},
\]
taking an empty maximum as zero. The step $Q_*$ is the first
almost blocked step in insertion order, with
$v_{Q_*}>1-\epsilon$ when $Q_*>0$.
Write $N_\alpha=\#\{t:v_t>\alpha\}$. By \eqref{eq:star},
\begin{equation}\label{eq:moderate}
 \E_1\ee^{2U N_\alpha}
 \le 1+\sum_{t=2}^m\ee^{2Ut}C^t x^{\alpha(t-1)}=1+o(1).
\end{equation}
Indeed $v_1=0$, the largest index in the set is at least
its cardinality, and $\alpha\log(1/x)\sim\sqrt\lambda$.

If $Q_*=q$, the integrand in \eqref{eq:residual} is at most
$\exp(Ur_0+U N_\alpha)(2q)^q$, with $0^0=1$.
For $t\le q$ use $(1-v_t)^{-1}\le2t-1$.
For $t>q$ the logarithm of the factor is at most $U$,
and it is zero if $t>r_0$ and $v_t\le\alpha$.
Take $q_0=\lfloor n^{1/24}\rfloor$. If $d=O(\sqrt n)$ then
$r_0=0$, and the total contribution from $Q_*\le q_0$ is at most
$1+o(1)$. In fact, by Cauchy--Schwarz,
\eqref{eq:moderate} and \eqref{eq:star} at $1/2$, the part
with $1\le Q_*\le q_0$ is at most
\[
 (1+o(1))\sum_{2\le q\le q_0}(2q)^q C^q x^{(q-1)/4}=o(1).
\]
Here $q-1\ge q/2$ and $q_0 x^{1/8}\to0$.
For $\sqrt n\ll d=o(n)$ the whole range $Q_*\le q_0$
contributes at most
$\exp(Ur_0+O(q_0 L)+o(1))=\exp(o(d^3/n))$.

\subsubsection{The contribution before the terminal set}
For $Q_*=q>0$ we have $q\le4D$, since
$\Delta_q\le 2Dq$ and $\Delta_q>B_q/2$.
Fix $q_0<q\le\min(4D,m)$ and a set $I$ of $q$ edges.
Uniformly in $I$ we claim
\begin{equation}\label{eq:early}
 \frac{\E_0[\one_{\{Q_*=q\}}\exp(\sum_{t>q}f(v_t))\mid S_q=I]}
      {\E_0\ee^F}
 \le\frac{(m)_q}{m^q}
        \exp\{(2\log 2+o(1))q+Ur_0\}.
\end{equation}
The coefficient $2\log 2$ matters. A constant factor per
forced rank in \eqref{eq:forced} would change the answer.

Prescribe also the order on $I$. For $t\ge q$, the live set $S_t$
is determined by $I$ and the outside order. In particular $Q_*=q$
tests only $v_q$ and the values $v_t$ for $t>q$.
Thus this extra conditioning leaves the average unchanged.
From each qualifying order $\pi$ move the sites of $I$
to distinct ranks above $q$ by exchanges with sites of
blocking cost at most $\delta=\lambda^{-1/4}$.
Put $\gamma=\lambda^{-1/8}$. There are at least
$(m(1-\gamma))^q$ choices. Indeed at most $Cmx\lambda/\delta$
sites have higher cost, and $2q+Cmx\lambda/\delta\le m\gamma$
for large $n$. The image orders $\rho$ are distinct by the argument
of Section~\ref{sec:tilt}. Use $i_j,c(i),w_j$ as there and set
$W(\rho)=\sum_j w_j c(i_j)$.

For $t>q$ write $u_t=(q/t)^2$ and $y_t=v_t(\rho)$.
For $t>\max(q,r_0)$ we have
\begin{equation}\label{eq:extswap}
 v_t(\pi)\le y_t+u_t+b_t,\qquad
 b_t\ge0,\qquad \sum_{t>\max(q,r_0)} b_t\le q\delta+4W(\rho).
\end{equation}
To see this put $S=S_t(\pi)$ and $T=S_t(\rho)$.
Then $I\subset S$ and $S\setminus I\subset T$.
Pairs of points internal to $I$ cost at most $B_q/B_t\le u_t$.
For mixed pairs, each site $i_j$ of $S\setminus I$ contributes
at most $4c(i_j)$, and we can sum over all of $T$.
A pair with both sites in $S\setminus I$ can newly be blocked
only by a site in $T\setminus S$, necessarily a displaced
site. Thus we may take
\[
 b_t=\frac{4\sum_{j\le t} c(i_j)+
                \sum_{h=uv\in T\setminus S}D_u(S)D_v(S)}{t^2}.
\]
The last sum after division costs at most the total blocking
cost of the displaced sites.

For $t>q$, each $f(v_t(\pi))$ is at most $U$.
Use this bound for $t\le r_0$, for $t-q<\gamma q$, and for
$y_t>\alpha$. The total cost is at most
$U(r_0+\gamma q+N_\alpha(\rho))$. At every other rank,
with $g=8(1+U)/\gamma$,
\begin{equation}\label{eq:secant}
 f(v_t(\pi))\le
     \phi(y_t)+f(u_t)+g(\alpha u_t+b_t).
\end{equation}
Indeed $(1-y_t)(1-u_t)\ge\gamma/4$ and
$1-v_t(\pi)\ge(1-y_t)(1-u_t)-(\alpha u_t+b_t)$.
If the subtracted quantity is at most half the product, use
$-\log(1-z)\le2z$ for $0\le z\le1/2$.
Otherwise the last term in \eqref{eq:secant} absorbs $U$.
We have $\sum_{t>q}u_t\le q$ and
\begin{equation}\label{eq:integral}
 \prod_{t=q+1}^m(1-u_t)^{-1}
 =\binom{2q}q\frac{(m!)^2}{(m-q)!(m+q)!}\le4^q .
\end{equation}
Summing \eqref{eq:secant} and using \eqref{eq:extswap} gives
\begin{align*}
 \sum_{t>q} f(v_t(\pi))\le{}&
 F(\rho)+q\log4+U(r_0+\gamma q)+gq(\alpha+\delta)\\
 &+U N_\alpha(\rho)+4g W(\rho).
\end{align*}
Both $U\gamma$ and $g(\alpha+\delta)$ tend to zero.

For the random cost under $\PP_1$, use \eqref{eq:product}
with $M\le K$ and $\exp(8g w_jc(i))-1\le8g\ee^{8g}w_jc(i)$.
This gives
\[
 \E_1\ee^{8g W}\le
 \exp\left(8g\ee^{8g}\frac K m\,Dq\sum_{t>r_0}t^{-1}\right)
 =\exp(o(q)),
\]
since $g=O(\lambda^{1/8}\log\lambda)$ and $D/m=O(x)$.
Cauchy--Schwarz and \eqref{eq:moderate} bound
$\E_1\exp(U N_\alpha+4g W)$ by $\exp(o(q))$.
Sum the exponential comparison over the distinct images,
divide by the number of destination choices and multiply by
$(m)_q$ for conditioning on the assigned ranks. This proves
\eqref{eq:early}.

\subsubsection{Exact contribution of a terminal graph}
Let $j_v$ denote the degree of $v$ in $I$.
Starting with the edges of $G\setminus I$ already inserted,
let $p_G(I)$ be the probability of completing precisely $G$.
Then
\begin{equation}\label{eq:terminal}
 \E_0\left[\one_{\{S_q=I\}}\exp\left(\sum_{t\le q}f(v_t)\right)\right]
 =\frac{(2q)!}{2^q(m)_q}\,\frac{p_G(I)}{\prod_v j_v!}.
\end{equation}
For each order of $I$, the product of the transition numerators
is $\prod_v j_v!$. Sum the order probabilities and use
$\prod_{t\le q} B_t=(2q)!/2^q$. The factor $1/(m)_q$ is the
uniform probability of the particular ordered terminal set.
Always $p_G(I)\le1$. Equality holds whenever the vertices of
positive residual degree span a clique of $G$. Indeed each
eligible pair must then realize one of the missing edges, and
each missing edge remains eligible until it is chosen.

The order on $I$ and the outside order are conditionally
independent given $S_q=I$. The conditional expression in
\eqref{eq:early} vanishes unless $v_q>1-\epsilon$.
Hence the contribution $D_q$ of $Q_*=q$ to \eqref{eq:residual}
satisfies
\begin{equation}\label{eq:D}
 D_q\le
 \exp\{(2\log2+o(1))q+Ur_0\}
 \frac{(2q)!}{2^q m^q}
 \sum_{I:\,|I|=q,\ v_q>1-\epsilon}\ \prod_v\frac{1}{j_v!}.
\end{equation}

\subsection{Counting the possible final graphs}\label{sec:upper}
The count involves two factors $1/j!$ at a vertex of residual
degree $j$. We use the generating function
\[
 Z(z)=\sum_{j\ge0}\frac{z^j}{(j!)^2},\qquad
 \mu(z)=\frac{z Z'(z)}{Z(z)} .
\]

Put $\theta=2q/d$. If $v_q>1-\epsilon$, some closed vertex
neighborhood $A$ of $G$ contains at least $(1-\epsilon)2q$
of the residual points. Indeed choose two residual points
independently with replacement. The probability that their
vertices are distinct nonneighbors in $G$ is at most
$2(B_q-\Delta_q)/(2q)^2<\epsilon$, because every such pair
is admissible. Average first over the second point.
The set $A$ has size $d+1$, with at most $n$ choices.

For prescribed degrees $(j_v)$ with sum $2q$, the number of
simple graphs is at most $(2q-1)!!/\prod_v j_v!$ by the pairing
model. Thus the sum in \eqref{eq:D}, for any $0<z'\le z$, is at
most
\begin{equation}\label{eq:gf}
 n(2q-1)!!\,z^{-2q}(z/z')^{2q\epsilon}
                 Z(z)^{d+1} Z(z')^{n-d-1}.
\end{equation}
Indeed take the product of the series, using $z$ on $A$ and
$z'$ outside, and retain only the appropriate degree vectors.
The loss from the outside degrees is at most
$(z/z')^{2q\epsilon}$. There are two factors $1/j_v!$ per
vertex, one from \eqref{eq:terminal} and one from counting graphs.

Use $z'=z(x/\lambda)^2$. Then $2q\epsilon\log(z/z')=o(q)$.
We will use
\[
 \log Z(z)\le\min(z,2\sqrt z)
\]
by comparison with $\ee^z$ and with the square of $\ee^{\sqrt z}$.
For $z=\theta^2$ we get $n\log Z(z')\le 4q/\lambda=o(q)$.
For $z=\theta$ use $n\log Z(z')\le2qx/\lambda^2=o(q)$.
The same $o(q)$ estimate holds on any compact range of
$(z,\theta)$ in $(0,\infty)^2$. Also $\log n+\log Z(z)=o(q)$
in these cases, since $q>q_0$, $q=O(d^2)$ and hence $d\to\infty$.
Stirling's formula and \eqref{eq:D} yield
\begin{equation}\label{eq:up}
 D_q\le\exp\left(3r_0\log\lambda+
   q\bigl[\log(d^2/n)+\Phi_z(\theta)+o(1)\bigr]\right)
\end{equation}
for each of these choices, where
\[
 \Phi_z(\theta)=3\log\theta-3+2\log2+
          (2/\theta)\log Z(z)-2\log z .
\]
In particular the factorial term satisfies
\[
 \frac1q\log\frac{(2q)!\,(2q-1)!!}{2^q m^q}
 =3\log(2q)-3-\log(2m)+o(1)
 =\log(d^2/n)+3\log\theta-3+o(1).
\]

\subsection{Completing the main proof}
Suppose $d=o(\sqrt n)$. Then $r_0=0$. In \eqref{eq:up} take
$z=\theta$ for $\theta\le1$ and $z=\theta^2$ for $\theta>1$.
The bounds $\log Z(z)\le z$ and $\log Z(z)\le 2\sqrt z$ give,
respectively,
\[
 \Phi_\theta(\theta)\le\log\theta-1+2\log2,\qquad
 \Phi_{\theta^2}(\theta)\le-\log\theta+1+2\log2.
\]
In particular our choice makes $\Phi_z(\theta)\le1+2\log2$.
Since $\log(d^2/n)\to-\infty$, every nonzero contribution
$D_q$ with $q>q_0$ is at most $e^{-q}$ for all large $n$.
Their sum tends to zero. The part with $Q_*\le q_0$ is at most
$1+o(1)$ by Section~\ref{sec:last}. Equations~\eqref{eq:normal}
and~\eqref{eq:residual} therefore give $NA(G)\le1+o(1)$ uniformly.
Equation~\eqref{eq:main} gives the matching lower bound.
Dividing by $s\to1$ proves the main theorem.

\section{The sharp threshold for individual graphs}\label{sec:threshold}
We prove Theorem~\ref{ext:threshold} by finding when the exponent
in \eqref{eq:up} can first become positive and constructing
targets that realize this gain. The same construction will give
the estimate near the threshold in Theorem~\ref{ext:window}.

\subsection{The critical constant}\label{sec:pointwise}
Use the functions $Z$ and $\mu$ of Section~\ref{sec:upper}.

There is a unique positive root $z_*$ of $3\mu(z)=2\log Z(z)$.
Put
\begin{equation}\label{eq:critical}
 c_*=\frac{z_*}{2\mu(z_*)^{3/2}}=0.9548175\ldots .
\end{equation}

\begin{theorem}[Pointwise threshold]\label{thm:threshold}
If $\limsup d/\sqrt n<c_*$ then $\max_G|NA(G)-1|\to0$ and
$\max_G|NP(G)-1|\to0$.
If $\liminf d/\sqrt n>c_*$ and $d\le n/2$ then some
$d$-vertex-connected $G$ satisfies $NP(G)\ge NA(G)\ge\exp(\Omega(d))$.
If $d/\sqrt n\to c_*$ and $d-c_*\sqrt n-c_*^2\log d\to+\infty$,
some $d$-vertex-connected $G$ satisfies $NA(G)\to\infty$.
\end{theorem}

We prove the first two assertions here and the third in
Section~\ref{sec:window}. For $\theta>0$ define

\begin{align}
 \Phi(\theta)&=3\log\theta-3+2\log2+
       \frac{2}{\theta}\inf_{z>0}\{\log Z(z)-\theta\log z\},\label{eq:phi}\\
 J(c)&=\sup_{\theta>0}\frac{\theta}{2}
                   \bigl(2\log c+\Phi(\theta)\bigr) .\label{eq:J}
\end{align}
In particular $J(c)=0$ for $0<c\le c_*$ and $J(c)>0$ for $c>c_*$.

\subsection{Optimizing the rate}\label{sec:optimization}

\begin{proposition}\label{prop:critical}
The equation $3\mu(z)=2\log Z(z)$ has a unique positive root $z_*$,
and
\[
 \sup_{\theta>0}\inf_{z>0}\Phi_z(\theta)=-2\log c_* .
\]
Both extrema are attained, with $\theta=\mu(z_*)$ and $z=z_*$.
\end{proposition}

\begin{proof}
Under probabilities $z^j/((j!)^2 Z(z))$, the mean of $j$ is
$\mu(z)$ and its variance is $z\mu'(z)>0$. The series for $Z$
gives $\E j^2=z$. The mean starts at zero and increases to
infinity since the mass below any fixed index tends to zero
as $z\to\infty$. Differentiating in $z$ shows that
$\Phi(\theta)=\inf_z\Phi_z(\theta)$ is attained at the
continuous choice $z=z(\theta)$ given by $\mu(z)=\theta$.
The elementary bounds
\begin{equation}\label{eq:ends}
 \Phi_\theta(\theta)\le\log\theta-1+2\log2,\qquad
 \Phi_{\theta^2}(\theta)\le-\log\theta+1+2\log2
\end{equation}
show that $\Phi$ tends to $-\infty$ at both ends.
Also $\theta\Phi(\theta)\to0$ at zero since $\mu(z)\sim z$ there.

Put $g=3\mu-2\log Z$. Differentiation gives
$\theta^2\Phi'(\theta)=g(z(\theta))$.
By $Z'+zZ''=Z$,
\[
 Z^2g'=3Z^2-3z(Z')^2-2ZZ',\qquad
 (Z^2 g')'=(Z')^2-2ZZ''<0 .
\]
Indeed $Z'/Z=\E[(j+1)^{-1}]$ and
$Z''/Z=\E[((j+1)(j+2))^{-1}]$. Apply Cauchy--Schwarz
and $(j+1)^{-2}\le 2/((j+1)(j+2))$, strict for $j>0$.
Thus $g$ starts at zero with positive slope and can switch
to decreasing at most once. It becomes negative somewhere since
$\Phi$ tends to $-\infty$ at infinity. This proves uniqueness and
places the maximum of $\Phi$ at $\mu(z_*)$. Substitution gives
$\exp(-\max\Phi/2)=z_*/(2\mu(z_*)^{3/2})$.
\end{proof}

For the numerical value one may bracket $z_*$ between
$7.085552745$ and $7.085552747$ by evaluating $g$ at the endpoints.
Sum $Z$ and $zZ'$ through index $24$ and bound each tail by twice
its first term. For the logarithm use
$\log w=2\sum_{j\ge0}t^{2j+1}/(2j+1)$, $t=(w-1)/(w+1)$,
on $w=2$ and $w=Z/32$ through $j=19$ with the geometric tail bound.
These rational comparisons give $0.95481750<c_*<0.95481752$.

\subsection{Consequences of the upper bound}\label{sec:subcritical}
Suppose first that $d=O(\sqrt n)$, so $r_0=0$.
If $\limsup d/\sqrt n<c_*$, \eqref{eq:ends} supplies
$D_q\le\exp(-c_1q)$ near both ends of the $\theta$ range
for some $c_1>0$. On the remaining compact interval use
$z=z(\theta)$ in \eqref{eq:up} for the same conclusion,
decreasing $c_1$ if necessary. Thus the sum over $q>q_0$
tends to zero. The small $Q_*$ bound, \eqref{eq:residual} and
\eqref{eq:normal} prove the subcritical assertion, including
normalization by $s\to1$.

\subsection{Forcing the last edges into a clique}\label{sec:clique}
For the lower bound fix a target $G$ containing $K_d$. If the
last $q$ edges lie in this clique, their conditional probability
of completion is one. The steps preceding those $q$ edges give an
additional gain. For example, the leading logarithmic term from
the singular product is
\[
 q\int_1^\infty-\log(1-y^{-2})\,\dd y=2q\log2 .
\]
We control the error closely enough to keep the next logarithmic
term as well.

\subsubsection{The conditional mean}
Let $I\subseteq E(G)$ have $q$ edges with $m-q\ge3$, and write
$\E_I$ for expectation under the uniform order given $S_q=I$.
The number of loops in \eqref{eq:delta} is
$A_t^\circ=\sum_v\binom{D_v(t)}2$.
Write $A^\circ(I)$ and $\Delta(I)$ for the values at $I$.
For $q\le t\le m$ put
\[
 R_k=\frac{(m-t)_k}{(m-q)_k},\qquad
 a_t^\circ=\frac{\ell t(t-1)}{m-1}.
\]
Thus $\E_0 A_t^\circ=a_t^\circ$. The exact conditional means are
\begin{align}
 \E_I A_t^\circ-a_t^\circ
 &=R_2(A^\circ(I)-a_q^\circ),\notag\\
 \E_I\Delta_t-B_t z_t
 &=R_3(\Delta(I)-B_qz_q)\label{eq:conditional}\\
 &\quad -(2\ell-1)(R_2-R_3)(A^\circ(I)-a_q^\circ).\notag
\end{align}
Indeed, reveal the ranks in increasing order. Given $S_t$
and $S_q=I$, the next site is uniform over $G\setminus S_t$.
The sum of the increments of $A_t^\circ$ over these choices is
\[
 K=\sum_{uv\in G\setminus S_t}(D_u+D_v)
   =2\ell t-2A_t^\circ .
\]
In the non-loop sum, the term at $uv\in G\setminus S_t$ is lost
when this edge is chosen. The increments on the other choices sum to
$(\ell-D_u)D_v+(\ell-D_v)D_u$, since no other edge meets both ends.
Hence the sum of the increments of $\Delta_t$ is
$(\ell+1)K-3(\Delta_t-A_t^\circ)$.
Subtracting the unconditional evolution, the conditional excesses
of $A_t^\circ$ and $\Delta_t+(2\ell-1)A_t^\circ$ get multiplied
by $1-2/(m-t)$ and $1-3/(m-t)$, respectively.
Iteration from $q$ gives \eqref{eq:conditional}.

\begin{proposition}\label{prop:clique}
Suppose $\mathcal I$ is a family of terminal sets $I$ with
$|I|=q\le m-3$, each supported on a clique of $G$.
Writing $j_v$ for the degrees in $I$, we have
\[
 A(G)\ge
 \frac{(d!)^n}{(2m-1)!!}\frac{(2q)!}{2^q(m)_q}
 \sum_{I\in\mathcal I}\frac{1}{\prod_v j_v!}
      \prod_{t>q}(1-\E_I\Delta_t/B_t)^{-1}.
\]
\end{proposition}

\begin{proof}
Apply \eqref{eq:ratio}, \eqref{eq:terminal} with $p_G(I)=1$
and conditional independence. Use Jensen's inequality for
the exponential and then for $f$ at each $t>q$.
\end{proof}

\subsubsection{The singular product}
Take $2\le d\le n/2$ with $d\to\infty$, and fix a copy of $K_d$
in $G$. Let $I$ be supported on this clique, with
$1\le q\le m/2$. Then
\[
 \Delta(I)=B_q-W_I,\qquad W_I=\sum_{uv\in I}j_uj_v .
\]
Write $p=t/m$. The probability that at least one of three specified
outside sites is in $S_t$ is $1-R_3\le3p$. Also
$0\le R_2-R_3\le(t-q)/(m-q)\le p$, by requiring two sites to
stay outside $S_t$ and the third to enter it.
For $1\le q\le t$ we have $z_q-z_t\le 2p$. In \eqref{eq:z}
the factor $(t-1)/(2t-1)$ increases and is at most $1/2$,
so the difference is at most
$\ell^2(t-q)/(2(m-1)(m-2))\le2p$, since $d^2\le m$.
Consequently \eqref{eq:conditional} gives
\begin{equation}\label{eq:prefix}
 B_t-\E_I\Delta_t\le(B_t-B_q)(1-z_t)+W_I+
       (5B_q+2d A^\circ(I))p .
\end{equation}
For an arbitrary prescribed $I$ the same bound holds with
$W_I$ replaced by the available count $B_q-\Delta(I)$.
By \eqref{eq:z}, $z_t\le\ell d/(2(m-1))\le x$,
using $(m-t)/(m-2)\le1$ for $t\ge2$.
In particular $(1-z_t)^{-1}\le1+2x$.

Both lower bounds use the following expression, with $J=I$ or
$J=I+e$ according to the conditioning,
\[
 \mathcal H(q,J)=P_*
 \frac{(2q)!(2q-1)!!}{2^q m^q}
 \prod_{t>q}(1-\E_J v_t)^{-1}.
\]
Suppose for $t>q$ that
\begin{equation}\label{eq:ratioError}
 B_t-\E_J\Delta_t\le (B_t-B_q)(1-z_t)(1+\xi_{t-q}),
 \qquad \xi_{t-q}\ge0 .
\end{equation}
Since
\[
 \frac{1-B_q/B_t}{1-(q/t)^2}
   =1+\frac{q}{(2t-1)(t+q)}\le1+\frac{q}{t^2},
\]
the logarithms of these corrections sum to at most one.
Combining the product formula in Section~\ref{sec:last}
with the pairing factor before estimating either one gives
\begin{align*}
 &\frac{(2q)!(2q-1)!!}{2^q m^q}
 \prod_{t>q}(1-(q/t)^2)^{-1}\\
 &\qquad=\frac1{4^q m^q}
 \left(\frac{(2q)!}{q!}\right)^3
 \frac{m!^2}{(m-q)!(m+q)!}
 \ \ge\ \exp\{F_m(q)-4q^2/m\},\\
 &\hspace{12mm} F_m(q)=q(3\log q+4\log2-3-\log m).
\end{align*}
Indeed $\log((2q)!/q!)\ge\int_q^{2q}\log u\,\dd u$ and the last
quotient is at least $((m-q)/(m+q))^q$. In particular there is
no loss of order $\log q$ from the factorials.
Equations \eqref{eq:deficit} and \eqref{eq:ratioError}, with
$f(z_t)\le2x$, give
\begin{align}
 \log\mathcal H(q,J)\ge{}& F_m(q)-\sum_{u=1}^{m-q}\log(1+\xi_u)
 \label{eq:Hlower}\\
 &{}-O(1+q^2/m+qx+d^2/n+xL).\notag
\end{align}

\subsubsection{Maximal terminal sets}
Suppose $d/\sqrt n$ belongs to a compact subinterval of $(0,\infty)$,
$q\asymp d$ and $\sum_v j_v^3=O(q)$. Write $U_I=\sum_v j_v^2$.
To sum over different $q$ without overlap, let $Q$ denote
the edges of the fixed clique. Require the site $e$ of rank
$q+1$ to lie in $G\setminus Q$. This makes $I$ maximal
among the terminal sets contained in $Q$. For each such $e$,
conditional on $S_q=I$ and this next site, the remaining
ranks are uniform on the complement of $I+e$. Hence the
mean deficit at $t>q$ is $\E_{I+e}\Delta_t$.
The events for different $I,e$ are disjoint.
The proof of Proposition~\ref{prop:clique} thus gives
\begin{equation}\label{eq:maximal}
 NA(G)\ge P_*\sum_I
 \frac{(2q)!}{2^q(m)_{q+1}\prod_v j_v!}
 \sum_{e\in G\setminus Q}\prod_{t>q}(1-\E_{I+e}v_t)^{-1},
\end{equation}
where $q=|I|$ may vary in the sum.

At least one endpoint of $e$ has residual degree zero in $I$,
so $\Delta(I+e)\ge\Delta(I)$. Its available count is at most
$W_I+B_{q+1}-B_q$ and $A^\circ(I+e)\le U_I+2q$.
Apply \eqref{eq:prefix} to $I+e$. Since $B_{q+1}-B_q=4q+1$,
\[
 B_t-\E_{I+e}\Delta_t
 \le(B_t-B_q)(1-z_t)+W_I+(4q+1)x+
     \bigl(40q^2+2d(U_I+2q)\bigr)t/m .
\]
For $u=t-q\ge1$, $B_t-B_q=u(4q+2u-1)\ge u(4q+u)\ge ut$.
We can therefore use
\[
 \xi_u=\frac{(1+2x)(W_I+(4q+1)x)}{u(4q+u)}+
        \frac{80q^2+4d(U_I+2q)}{mu}.
\]
Partial fractions give $\sum_{u\ge1}1/(u(4q+u))
\le (1+\log(4q))/(4q)$. As $U_I=O(q)$, $q^2/m=O(1/d)$
and $x=O(1/d)$, summing $\log(1+\xi_u)\le\xi_u$ gives
\begin{equation}\label{eq:precision}
 \log\mathcal H(q,I+e)\ge F_m(q)-\eta W_I-O(1),\qquad
 \eta=\frac{(1+2x)(1+\log(4q))}{4q}.
\end{equation}

\subsubsection{A weighted count on the clique}
The simplicity criterion of Janson \cite[Theorem~1.1]{J}
gives a positive lower bound on the probability of a simple
pairing when $\sum_v j_v^2=O(q)$. Here we need a weight as well,
and later we allow a growing average degree. A switching of the type
illustrated by McKay \cite[Fig.~2]{McK} handles both tasks.

\begin{lemma}\label{lem:weighted}
Fix nonnegative integer degrees $j_v\le D_*$ summing to $2q$. Put
$A_*=\sum_v(j_v^2+j_v^3)$ and take $0<M\le2q-2D_*(D_*+1)$.
For $\eta\ge0$ the sum over all simple realizations
of these degrees satisfies
\[
 \sum_I\exp(-\eta W_I)
 \ \ge\
 \frac{(2q-1)!!}{\prod_v j_v!}
 \exp\left(-\frac{A_*}{2M}-\eta\,\frac{(\sum_v j_v^2)^2}{2M}\right).
\]
\end{lemma}

\begin{proof}
Permute the $2q$ distinct points into slots equipped with a fixed
pairing $x\mapsto p(x)$. Let $T$ be the set of distinct non-loop
edges so obtained, and let $C_k$ count the permutations with
$q-|T|=k$. Call a slot bad if its pair is a loop or its edge occurs
more than once. There are at least $2k$ such slots.

For a given $x$, exchange the points in $x$ and $y$ if the
vertex at $y$ lies outside the closed $T$-neighborhood of the
vertex at $p(x)$ and that at $p(y)$ lies outside the corresponding
neighborhood of the vertex at $x$. At least $M$ choices of $y$
satisfy this rule. The two old pairs use disjoint vertex sets,
and the new edges lie outside $T$. They coincide only if the old
pairs were both loops.

When $x$ is bad, the first old pair accounts for no loss of
support, since any duplicate survives. Thus $k$ decreases by one
or two. In the image the vertices at $y$ and $p(x)$ are equal
or adjacent. For each image the number of possible ordered
reverse choices $x,y$ is at most
\[
 \sum_v j_v^2 + 2\sum_{uv\in T_{\rm image}} j_u j_v
 \le A_* ,
\]
as the support degrees are at most $j_v$.
The image and $x,y$ determine the original permutation.
Put $P(t)=\sum C_k t^k$. For $0<t\le1$, weight each exchange
from a bad slot by $t^{k-1}$. Its image with defect $k'$ has
$t^{k'}\ge t^{k-1}$. Counting in both directions gives
$2MP'(t)\le A_*P(t)$. Consequently $P(t)\exp(-tA_*/(2M))$
is nonincreasing on $[0,1]$ and
$C_0\ge\exp(-A_*/(2M))(2q)!$.

For a simple pairing every exchange under the same rule
preserves simplicity. Put $w_x=j_v$ if the point at $x$ is at $v$.
Sum $w_x w_{p(x)}$ over all simple permutations, all slots $x$
and allowed destinations $y$. The result is at least
$2M\sum_{\rm simple}W_T$. In the image the summand is
$w_y w_{p(x)}$. Dropping the destination restriction gives at
most $C_0(\sum_v j_v^2)^2$. Thus the average of $W_T$ over
simple permutations is at most $(\sum_v j_v^2)^2/(2M)$.
Each simple realization occurs $q!2^q\prod_v j_v!$ times.
Jensen's inequality proves the claim.
\end{proof}

\subsection{Lower bounds near the square-root scale}\label{sec:root}

For every fixed $z>0$ put $\theta=\mu(z)$.
With $c=d/\sqrt n$ in a compact positive interval, we prove
\begin{equation}\label{eq:window}
 \log(NA(G))\ \ge\
 d\left\{\log Z(z)-\tfrac32\left(\frac{z}{2c}\right)^{2/3}\right\}
       -\frac{z^2}{4\theta^2}\log d-O(1).
\end{equation}
Assign independent degrees $j_v$ to $d-1$ of the clique vertices
with law $z^j/((j!)^2Z(z))$. At the last vertex use $0$ or $1$ to
make the sum even. For a random degree with this law, the first
moment is $\theta$ and the second is $z$. All higher moments exist.
Chebyshev's inequality for the sums of the degrees and their squares,
and Markov's inequality for the sum of cubes, give probability
bounded away from zero to the set of profiles satisfying
\[
 2q=\sum_v j_v=d\theta+O(\sqrt d),\qquad
 U_I=dz+O(\sqrt d),\qquad \sum_v j_v^3=O(d).
\]
Assigning the last degree under the same independent law costs at
most a constant factor, since both possible values have positive
probability. Hence the total weight
$\sum z^{2q}/\prod_v(j_v!)^2$ over these even profiles is at least
a positive constant times $Z(z)^d$.

For each such profile $\sum_v j_v^3=O(q)$. Thus in
Lemma~\ref{lem:weighted} we may take $D_*=\max_v j_v=O(q^{1/3})$,
$M=2q-2D_*(D_*+1)=2q(1-O(q^{-1/3}))$, and $A_*=O(q)$. In particular
\[
 \eta\,\frac{U_I^2}{2M}
   =\frac{z^2}{4\theta^2}\log d+O(1).
\]
Use \eqref{eq:maximal} and \eqref{eq:precision}. Since
$(m)_{q+1}\le m^{q+1}$ and there are at least $m/2$ choices of
$e$, we apply Lemma~\ref{lem:weighted}. With the additional
factor $1/\prod_v j_v!$ in \eqref{eq:maximal}, the contribution
of all realizations of this profile together is at least
\[
 \frac{1}{\prod_v(j_v!)^2}
 \exp\left\{F_m(q)-\frac{z^2}{4\theta^2}\log d-O(1)\right\}
\]
to $NA(G)$. With $h=2q/d$ we have
\begin{align}
 \frac{F_m(q)-2q\log z}{d}+\log Z(z)
 &=\frac h2(2\log c+3\log h-3+2\log2)\notag\\
 &\qquad+\log Z(z)-h\log z .\label{eq:scalar}
\end{align}
Minimizing the right-hand side over $h>0$ gives
$h=(z/(2c))^{2/3}$. Summing over profiles proves \eqref{eq:window}.

When $d/\sqrt n\to c>c_*$, take $z=z_*$ and
$\theta_*=\mu(z_*)$ in \eqref{eq:window}. The identity
$\log Z(z_*)=3\theta_*/2$ makes the limiting coefficient of $d$
equal to
\[
 \tfrac32\theta_*\big(1-(c_*/c)^{2/3}\big)>0.
\]
Thus $\log(NA(G))=\Omega(d)$ for such sequences.

\subsection{Growing average residual degree}\label{sec:growing}
Suppose $d/\sqrt n\to\infty$ and $d\le n/2$.
Take even $j\asymp d^2/n$, $1\le j\le d/8$, $q=jd/2$, and
all $j$-regular residual graphs on the clique.
Then $W_I=qj^2$ and $dA^\circ(I)\le 2q^2$.
Using \eqref{eq:prefix} directly with $J=I$, we may take
\[
 \xi_u=\frac{2W_I}{u^2}+\frac{28q^2}{mu}
\]
in \eqref{eq:ratioError}. For $K=\lceil 2\sqrt{W_I}\rceil$,
the arithmetic-geometric mean inequality gives
\[
 1+\xi_u\le
 \left(1+\frac{K^2}{u^2}\right)
 \left(1+\frac{98q^4}{m^2 W_I}\right).
\]
Up to $K$, the logarithm of the first factor sums to at most
$2\sum_{u\le K}\log(2K/u)\le4K$. Beyond $K$ its sum is at
most $K^2\sum_{u>K}u^{-2}\le K$. Adding the contribution of the second factor gives
\[
 \sum_{u=1}^{m-q}\log(1+\xi_u)\le 5K + \frac{98q^4}{m W_I}.
\]
After division by $q$, this is $O(\sqrt{j/d}+1/q+x)$.

In Lemma~\ref{lem:weighted} take $\eta=0$, $D_*=j$ and
$M=q$, so $A_*/(2M)=j+j^2$.
Proposition~\ref{prop:clique}, $(m)_q\le m^q$ and
\eqref{eq:Hlower} consequently yield
\[
 \log(NA(G)) \ge F_m(q)-2d\log(j!)
 -O\left(1+\frac{q^2}{m}+qx+\frac{d^2}{n}+xL
                 +q\sqrt{j/d}+j^2\right).
\]

Take $j\sim\alpha d^2/n$ for a sufficiently small fixed
$\alpha\in(0,1/8)$. All errors divided by $q$ are bounded by
an absolute constant for large $n$. Hence
\[
 \frac{\log(NA(G))}{q}\ge \log(1/\alpha)-O(1)
\]
and $\log(NA(G))=\Omega(d^3/n)$. For $d/n$ bounded away from
zero the upper bound $\log N\le\binom n2\log2$ has the same order.

Thus whenever $\liminf d/\sqrt n>c_*$ and $d\le n/2$,
the ratio $\log(NA(G))/d$ is bounded below by a positive
constant for all large $n$. Indeed, if the lower bound failed
we could choose a subsequence on which this ratio has limsup at
most zero. On a further subsequence $d/\sqrt n$ either tends
to a finite $c>c_*$ or tends to infinity. The lower bounds
just proved exclude both cases.

\subsection{Maximally connected targets}\label{sec:connected}
For every feasible $2\le d\le n/2$ a $d$-vertex-connected
$d$-regular target containing $K_d$ exists. Use the construction
of Bhasker, Samad and West \cite[proof of Theorem~3]{BSW} with
a Harary graph \cite{H}. Start on $n-d+1$ vertices in cyclic order. Join each vertex to its
$k=\lfloor d/2\rfloor$ nearest neighbors on each side and
add antipodal pairs for odd $d$, when this order is even.
A separating deletion requires two gaps of at least $k$ deleted
vertices. With fewer than $d$ deletions this can occur only for
odd $d$, with exactly two gaps of length $k$ and no further
deletions. Translating the shorter surviving interval by half
the cycle then maps it into the longer one, so the antipodal
edges connect the intervals.

Replace one vertex by $K_d$ and attach its neighbors bijectively
to the clique vertices. If fewer than $d$ vertices are deleted,
of which at most $d-2$ are outside the clique, the surviving
outside vertices remain connected by connectivity of the original
graph after deleting the replaced vertex as well. One of the
disjoint attachments survives. If $d-1$ outside vertices are
deleted, the intact clique contracts to the original vertex and
connectivity follows again. This proves the threshold assertion.

Since $NP(G)=NA(G)/s\ge NA(G)$, these targets prove the
second assertion of Theorem~\ref{thm:threshold} and complete
Theorem~\ref{ext:threshold}.

\section{A logarithmic correction at the threshold}\label{sec:window}
To prove Theorem~\ref{ext:window} we retain the logarithmic loss
in \eqref{eq:window}. The leading term alone vanishes at $c_*$.
Let $G$ be one of the connected clique targets just constructed
and write $c=d/\sqrt n$.

At $z=z_*$, write $\theta_*=\mu(z_*)$. Then
$z_*^2/(4\theta_*^2)=c_*^2\theta_*$. Concavity gives
$\tfrac32(1-y^{2/3})\ge1-y$ for $y>0$. Taking $y=c_*/c$,
\eqref{eq:window} yields
\begin{equation}\label{eq:border}
 \log(NA(G))\ge
 \theta_*\bigl(d-c_*\sqrt n-c_*^2\log d\bigr)-O(1).
\end{equation}

Indeed, the leading term at $z_*$ is
$d(3\theta_*/2)(1-(c_*/c)^{2/3})$, and $d(c_*/c)=c_*\sqrt n$.
The right side of \eqref{eq:border} tends to infinity under
the hypotheses of Theorem~\ref{ext:window}. This proves the last
assertion of Theorem~\ref{thm:threshold} for a single run,
and $NP(G)\ge NA(G)$ gives Theorem~\ref{ext:window}.
The inequality controls just one side of the transition.

\section{The largest probability ratio}\label{sec:rates}
To prove Theorem~\ref{ext:rates} we must match the upper bound
over all targets with a lower bound for each target containing
a $d$-clique. We compare their logarithms before and after restarts.
Recall the rate function $J$ from \eqref{eq:J}.

\begin{theorem}[Extreme likelihoods]\label{thm:extreme}
For $D=A$ or $P$, let $M_D=\max_G ND(G)$. Then
\[
 \frac{\log M_D}{d}\longrightarrow J(c)
       \quad\text{if }d/\sqrt n\to c\in(0,\infty),\qquad
 \log M_D\sim \frac{2d^3}{n}
       \quad\text{if }\sqrt n\ll d=o(n).
\]
In both formulas one may replace $M_D$ by $ND(G)$ for any target
containing a clique of order $d$.
\end{theorem}

\subsection{Upper bounds for arbitrary targets}

If $d/\sqrt n\to c>0$, the tail bounds of \eqref{eq:ends} and the
optimized compact bound of \eqref{eq:up} give
\[
 \limsup\frac{\log M_A}{d}\le J(c)
\]
since $J(c)\ge0$ and $\log m=o(d)$. Finally let
$\sqrt n\ll d=o(n)$ and put $R_*=d^3/n$. Using $z=\theta^2$
throughout gives
\[
 D_q\le\exp\{3r_0\log\lambda+
                q[\log(2\ee R_*/q)+o(1)]\}.
\]
For any real $\eta$ the maximum over $q>0$ of
$q[\log(2\ee R_*/q)+\eta]$ is $2R_*\ee^\eta$.
Since $r_0\log\lambda+\log m=o(R_*)$, the small $Q_*$
estimate and \eqref{eq:large} give $\log M_A\le(2+o(1))R_*$.

\subsection{Matching lower bounds from clique targets}
Assume $G$ contains a clique of order $d$.

To find the extreme rate at a fixed limiting multiplier $c>0$,
use \eqref{eq:scalar} directly. As $d/\sqrt n\to c$, its value
at the profiles used for \eqref{eq:window} tends uniformly to
$\theta(2\log c+\Phi(\theta))/2$ for each fixed $z>0$,
by the minimizing property of $z$ at $\theta=\mu(z)$.
Taking the supremum over $z$ gives the lower bound $J(c)$.

For the larger degrees take the $j$-regular residual graphs
on the clique from Section~\ref{sec:threshold}. Their lower
bound on $\log(NA(G))$ applies as follows.

When $\sqrt n\ll d=o(n)$, take $j\sim4d^2/n$.
In the lower bound of Section~\ref{sec:growing}, every error is $o(q)$. Since $\log(j!)=j\log j-j+O(\log j)$,
\begin{align*}
 \frac{\log(NA(G))}{q}
 &\ge\log(d^2/n)+3\log j-3+2\log2-\frac4j\log(j!)-o(1)\\
 &=\log(4\ee d^2/(nj))-o(1)=1-o(1).
\end{align*}
As $q\sim2d^3/n$, this proves the extreme likelihood formulas
for $A$. For $P$ use $s\to1$ in the bounded $d/\sqrt n$ range
and \eqref{eq:large} for the larger degrees.

Together the bounds prove Theorem~\ref{thm:extreme}, hence
Theorem~\ref{ext:rates}. Thus $\log(NP(G))$ and $\log M_P$ agree to within $o(d)$ in
the first regime and $o(d^3/n)$ in the second for each such
clique target.

\section{Discussion}\label{sec:discussion}

\subsection{Mathematical implications and limitations}

A schedule that contains a clique can receive an enormous
relative advantage when the last few matches are nearly forced.
At $d\sim\sqrt n$ this happens even for some schedules whose
graph remains connected after the removal of any $d-1$ teams.
Restricting attention to highly connected targets therefore
cannot guarantee small relative errors. The affected schedules
can still be so rare that their excess probability contributes
very little to total variation.

The bound for total variation depends on the total shortfall over
all graphs. It can lose precision if a typical graph receives a
small share in one run simply because the run often fails.
Conditioning on success would cancel a loss common to all graphs.

\subsection{Open questions and promising directions}

Where does total variation first stay away from zero? Does a
single run have a probability of success bounded away from zero
for all $d\le n/2$, as asked in~\cite[Conjecture~5.1]{W}?
At $d\asymp n^{2/3}$ the accumulated error in the pair
estimate of Proposition~\ref{prop:pairs} may be of constant
order. Computing the first such term and testing whether it
depends on the target graph would help separate a change in
success probability from a change in the output distribution.

When $d/\sqrt n\to c_*$, does
$d-c_*\sqrt n-c_*^2\log d\to-\infty$ imply vanishing uniform
relative error? The lower bound \eqref{eq:border} keeps the cost
of the admissible pairs left inside a clique. A matching upper
bound must handle sets that are nearly cliques. A useful first case
is a terminal set for which only a bounded number of edges among
vertices of positive residual degree are missing.

\subsection{AI usage}

Generative AI (OpenAI Codex, GPT-6) supported the literature search and helped develop
the likelihood estimates, extremal constructions, exposition,
Lean proofs and computational tests. Separate AI reviews examined
the sampler law, enumeration input, moment bounds and examples.
No human verification is claimed.

\subsection{Lean formalization}

The Lean~4 libraries \texttt{EdgeOrders}~\cite{leanEdgeOrders}
and \texttt{RankTilt}~\cite{leanRankTilt} supply the graph counts
and the estimates on edge orders. The joint proof in
\texttt{checks/Joint.lean} uses \texttt{regularEnumeration} as a
hypothesis for the asymptotic results. This is the estimate
$N/N_0\to1$ of Liebenau and Wormald~\cite[p.~2]{LW}. Their
enumeration theorem, used here with $1\le d\le n-2$ and $nd$
even, lies outside the formalization.
The finite proofs cover uniform choice of legal point pairs, the
restart law, the case $d=1$ and the construction of maximally
connected targets. The declaration \texttt{RankTilt.criticalBracket}
checks the numerical bounds in Section~\ref{sec:threshold}.

In the namespace \texttt{RegularOrders}, the declarations
\texttt{bulkThroughScale} and \texttt{totalVariation} give
Theorem~\ref{thm:bulk}. For Theorem~\ref{thm:threshold},
\texttt{relativeUniform} treats degrees below the threshold.
The declaration \texttt{supercriticalTargets} treats the
supercritical range. Near the threshold,
\texttt{criticalTargets} uses the surplus condition of
Theorem~\ref{ext:window}. For Theorem~\ref{thm:extreme} the proof uses
\texttt{rootMaximum} and \texttt{growingMaximum} for the maximum,
and \texttt{rootClique} and \texttt{growingClique} for clique
targets. The flag \texttt{retry} selects $P$ when true and $A$
when false.

\end{document}